\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,array,booktabs,microtype}
\usepackage[a4paper,hmargin=28mm,top=26mm,bottom=28mm,footskip=12mm]{geometry}
\usepackage[hidelinks]{hyperref}
\hypersetup{
  pdftitle={Grothendieck--Serre and Stable SK1 Surjectivity for SL1(D) over Arbitrary Four-Dimensional Regular Local Rings},
  pdfauthor={Peiwei Wu and Qian Peng},
  pdfsubject={Grothendieck--Serre conjecture, Azumaya algebras, reduced norms, algebraic K-theory}
}

\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]

\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{definition}
\newtheorem{example}[theorem]{Example}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\Nrd}{\operatorname{Nrd}}
\newcommand{\SK}{\mathrm{SK}_1}
\newcommand{\SL}{\mathrm{SL}}
\newcommand{\GL}{\mathrm{GL}}
\newcommand{\SB}{\operatorname{SB}}
\newcommand{\Spec}{\operatorname{Spec}}
\newcommand{\Frac}{\operatorname{Frac}}
\newcommand{\Hom}{\operatorname{Hom}}
\newcommand{\End}{\operatorname{End}}
\newcommand{\Ext}{\operatorname{Ext}}
\newcommand{\im}{\operatorname{im}}
\newcommand{\coker}{\operatorname{coker}}
\newcommand{\ind}{\operatorname{ind}}
\newcommand{\ord}{\operatorname{ord}}
\newcommand{\htp}{\operatorname{ht}}
\newcommand{\trdeg}{\operatorname{trdeg}}
\newcommand{\et}{\mathrm{\acute{e}t}}

\title{Grothendieck--Serre and Stable $\mathrm{SK}_1$ Surjectivity for $\mathrm{SL}_1(D)$ over Arbitrary Four-Dimensional Regular Local Rings}
\author{Peiwei Wu \and Qian Peng\thanks{Corresponding author: \texttt{qianpeng@student.unimelb.edu.au}.}}
\date{2027-01-03}

\begin{document}
\maketitle

\begin{abstract}
Let \(A\) be an arbitrary Noetherian regular local ring of dimension four with fraction field \(F\), and let \(D\) be an Azumaya \(A\)-algebra of arbitrary degree \(n\). We prove that the image of \(K_1(D)\to K_1(D_F)\) consists precisely of all classes whose reduced norm lies in \(A^\times\). Consequently, \(A^\times\cap\Nrd(D_F^\times)=\Nrd(D^\times)\), the Grothendieck--Serre kernel \(\ker(H^1_{\et}(A,\SL_1(D))\to H^1_{\et}(F,\SL_1(D_F)))\) is trivial, and the stable reduced Whitehead map \(\SK(D)\to\SK(D_F)\) is surjective. The theorem holds without excellence, Nagata, Henselian, residue-field, or base-presentation hypotheses, and allows ramified mixed characteristic (\(p\in\mathfrak{m}^2\)) together with wild degree (\(p\mid n\)). Building on the support-filtration reduction of Colliot-Th\'el\`ene and Ojanguren, we eliminate the obstruction directly in the Grothendieck group of finite \(A\)-torsion right \(D\)-modules. Curves are moved off singular formal fibres by one residual intersection over independent coefficients; surfaces are prepared by principalizing a fixed coordinate ideal on the puncture without normalizing its curves, reduced to local complete intersections on the puncture via Hilbert--Burch linkage decreasing minimal generator counts, and pushed by two further cuts into Lipman's surface-resolution regime without invoking excellence of \(A\).
\end{abstract}

\section{Introduction, main theorem, and relation to prior work}\label{sec:intro}

Let \((A,\mathfrak{m})\) be a Noetherian regular local ring with fraction field \(F=\Frac(A)\) and residue field \(k=A/\mathfrak{m}\), and let \(D\) be an Azumaya \(A\)-algebra of degree \(n\). Writing \(K_1(C)=\GL_\infty(C)_{\mathrm{ab}}\) for stable algebraic \(K_1\) and \(\SK(C)=\ker(\Nrd:K_1(C)\to Z(C)^\times)\) for the stable reduced Whitehead group of \(C\in\{D,D_F\}\), our main result settles the reduced-norm lifting, Grothendieck--Serre, and stable \(\SK\) surjectivity problems for \(\SL_1(D)\) over every four-dimensional regular local ring.

\begin{theorem}\label{thm:main}
Let \(A\) be a Noetherian regular local ring of dimension four, \(F=\Frac(A)\), and \(D\) an Azumaya \(A\)-algebra of degree \(n\). Then
\begin{equation}\label{eq:k1-image}
  \im\bigl(K_1(D)\longrightarrow K_1(D_F)\bigr)
  = \bigl\{\xi\in K_1(D_F) : \Nrd(\xi)\in A^\times\bigr\}.
\end{equation}
In particular,
\begin{equation}\label{eq:gs-norm}
  A^\times\cap\Nrd(D_F^\times)=\Nrd(D^\times),
  \qquad
  \ker\bigl(H^1_{\et}(A,\SL_1(D))\longrightarrow H^1_{\et}(F,\SL_1(D_F))\bigr)=1,
\end{equation}
and the natural homomorphism \(\SK(D)\to\SK(D_F)\) is surjective.
\end{theorem}

Theorem~\ref{thm:main} requires no excellence, Nagata, Henselian, residue-field, or base-presentation hypothesis. In particular, it covers ramified mixed characteristic \((0,p)\) with \(p\in\mathfrak{m}^2\), arbitrary finite or imperfect residue fields, varying Azumaya algebras over the base, and wild index \(p\mid \ind(D_F)\) (and \(p\mid n\)). Neither Popescu's regular-approximation theorem nor classical Bertini theorems over imperfect fields are invoked.

\subsection{The support obstruction and overview of the proof}\label{subsec:overview}

For each \(j\ge 1\), let \(\mathcal{M}^j\) denote the abelian category of finitely generated right \(D\)-modules whose support on \(S=\Spec A\) has codimension at least \(j\). Write
\[
  H(A,D)=K_0(\mathcal{M}^1),
  \qquad
  J(A,D)=\im\bigl(K_0(\mathcal{M}^2)\longrightarrow K_0(\mathcal{M}^1)\bigr),
  \qquad
  U_D=\frac{A^\times\cap\Nrd(D_F^\times)}{\Nrd(D^\times)}.
\]
As shown in Section~\ref{sec:ktheory}, Quillen's localization and resolution theorems together with elementary block-matrix reduction yield a short exact sequence in every dimension:
\begin{equation}\label{eq:joint-exact}
  0 \longrightarrow \frac{\SK(D_F)}{\im\SK(D)}
    \longrightarrow J(A,D)
    \xrightarrow{\;\Nrd\;} U_D
    \longrightarrow 1.
\end{equation}
Thus proving \(J(A,D)=0\) simultaneously establishes \eqref{eq:k1-image}, triviality of the Grothendieck--Serre kernel \(U_D\), and surjectivity of \(\SK(D)\to\SK(D_F)\).

A key arithmetic subtlety already appears at height-two primes \(v\) of a fourfold. Put \(i_v=\ind(D_{\kappa(v)})\) and \(i_F=\ind(D_F)\). A finite projective \(D\)-module of ordinary rank \(n i_F\) restricts at \(v\) to \(i_F/i_v\) copies of the simple \(D_{\kappa(v)}\)-module. Hence multiplying a scalar relation for \(A/v\) by a projective \(D\)-module only cancels a multiple of the desired class at \(v\), and whenever the index drops (\(i_v<i_F\)) the factor \(i_F/i_v\) obstructs naive scalar transfer. Working instead directly with an individual simple module represented by a \(\kappa(v)\)-point of the generalized Severi--Brauer scheme \(X=\SB_{i_v}(D)\), we construct universal Koszul intersections in the torsion category \(H(A,D)\) itself: because the codimension \(r=c+4-a\) satisfies \(r-1\ge c+1\), removing one section still leaves a generically empty intersection, so the Euler class of the full intersection vanishes directly in \(H(A,D)\) with multiplicity one on the original component, even when \(p\mid i_F\).

To eliminate \(J(A,D)\) without excellence or Nagata hypotheses, we induct on the support dimension \(a\in\{0,1,2\}\) simultaneously over all four-dimensional regular local rings and Azumaya algebras:
\begin{enumerate}
  \item \emph{Local complete intersections (Sections~\ref{sec:cuts}--\ref{sec:lci}).} Over an independent coefficient extension \(A(T)=A[T]_{\mathfrak{m}A[T]}\) (which injects on \(H(-,D)\) by Koszul Euler specialization, including over finite and imperfect residue fields), the graph of a classifying map extends a bundle on a projective local complete intersection \(Y\) of dimension \(a\le 2\) to a smooth ambient \(M\). Blowing up \(Y\) in \(M\) and intersecting \(r\) independent divided sections strictly drops the closed-fibre dimension, killing the Euler class by induction.
  \item \emph{Curves (Sections~\ref{sec:recovery}--\ref{sec:curves}).} An arbitrary integral curve \(Y\) over a non-excellent fourfold may have nonfinite normalization and nonreduced completion (Example~\ref{ex:nonexcellent}). A single residual intersection over \(A(T)\) moves \(Y\) to a curve \(Y^+\) whose base change to the excellent completed-base coefficient ring \(B_1=\widehat{A}(T)\) is regular on the puncture. Regularity of \(B_1\to\widehat{B}_1\) implies reducedness of \(\widehat{C}_0\) for \(C_0=\Gamma(Y^+,\mathcal{O}_{Y^+})\), which bounds the lengths of all finite birational extensions of \(C_0\) and forces finite normalization without assuming \(A\) is Nagata.
  \item \emph{Surfaces (Sections~\ref{sec:prepare}--\ref{sec:two-cuts}).} For a height-two prime \(v\), we first resolve the indeterminacy of the rational classifying map \(V(v)\dashrightarrow X\) over the puncture \(U=S\setminus\{\mathfrak{m}\}\) by principalizing a fixed coordinate ideal on a one-dimensional local domain via strict colength descent, without normalizing its curves. Blowing up regular closed points of the ambient produces a projective surface \(Y\subset M=\mathbf{P}^N_A\times_A X\) whose ideal at every non-lci point over \(U\) is generated by \(c\) regular ambient parameters followed by \(b\ge 3\) generators of a perfect height-two ideal in a three-dimensional regular local ring. By an explicit Hilbert--Burch linkage calculation (Lemma~\ref{lem:hb}), each residual intersection preserves finiteness on the puncture, introduces no new non-lci points, and strictly decreases \(b\) at every surviving non-lci point. After finitely many steps the surface is a local complete intersection on the puncture. Two further residual cuts achieve triple disjointness on the puncture, allowing a blowup calculation over the excellent coefficient ring \(B_2\) to verify regularity of the completed puncture. Double duality over a Gorenstein two-dimensional quotient then constructs a finite normal algebra \(C\) satisfying Lipman's exact surface-resolution criterion \cite{Lipman1978,Stacks0BGP}, yielding a regular projective model whose Euler class vanishes by the lci case.
\end{enumerate}

\subsection{Relation to previous work}\label{subsec:prior}

The fundamental reduction from vanishing of the support-filtration image \(J(A,D)=\im(K_0(\mathcal{M}^2)\to K_0(\mathcal{M}^1))\) to reduced-norm injectivity \(A^\times\cap\Nrd(D_F^\times)=\Nrd(D^\times)\) goes back to Colliot-Th\'el\`ene and Ojanguren \cite[\S5, Conjecture~5.1 and Theorem~5.2]{CTO1992}, who proved the two-dimensional case in \cite[Theorem~5.4]{CTO1992}. In the equicharacteristic setting, Panin and Suslin \cite[Theorems~I--II and \S1.1]{PS1997} established reduced-norm injectivity and the Azumaya Gersten conjecture for geometric semilocal rings, and Panin \cite[\S5.1, Theorem~B]{Panin2003} established the Azumaya Gersten complex over arbitrary equicharacteristic regular local rings. The most direct mixed-characteristic precursor for \(\SL_1(D)\) is Panin \cite[Theorems~3.1--3.2 and Proposition~5.2]{Panin2025}, which proves reduced-norm lifting and the associated Azumaya \(K\)-theoretic support effacement in the unramified case and for regular local rings geometrically regular over a discrete valuation ring; however, it does not address arbitrary ramified regular local fourfolds.

More broadly, the Grothendieck--Serre conjecture for general reductive groups was proved over regular local rings containing an infinite field by Fedorov and Panin \cite{FP2015} and containing any field by Panin \cite{Panin2020}. In unramified mixed characteristic it was established for quasi-split groups by \v{C}esnavi\v{c}ius \cite{Ces2022}, for groups with totally isotropic adjoint quotient by \v{C}esnavi\v{c}ius and Fedorov \cite{CF2025}, and for all reductive groups over Noetherian semilocal rings flat and geometrically regular over a Dedekind ring by Liu \cite[Theorem~1.3 and Corollary~1.4]{Liu2026}. In ramified mixed characteristic, Guo \cite[Theorem~1.1]{Guo2026} treated quasi-split reductive groups over arbitrary regular local rings of dimension two.

The present work also builds directly on, and sharpens the scope relative to, our earlier preprints and recent regular-approximation work:
\begin{itemize}
  \item \emph{Excellent bases of dimension at most five and arithmetic all-dimensional cases.} In \cite[Theorem~1.1]{WP2026Exc5} (and \cite[Theorem~1.1, \S\S2, 5--6]{PW2026Unb}), both reduced-norm lifting and stable \(\SK\) surjectivity for \(\SL_1(D)\) are proved over \emph{excellent} regular local rings of dimension at most five (with arbitrary degree and residue field). Furthermore, \cite[Theorem~1.2]{WP2026Exc5} establishes an all-dimensional result for regular local rings essentially of finite type over \(\mathbb{Z}_{(p)}\) under a generic-index hypothesis including \(p\nmid\ind(D_F)\), while \cite{PW2026Unb} treats regular local homomorphisms from excellent bases of dimension at most five under a localization hypothesis at the generic point of the closed fibre. The precise advance of Theorem~\ref{thm:main} over \cite{WP2026Exc5,PW2026Unb} is the complete removal of excellence, Nagata, and base-presentation hypotheses in dimension four, via the curve principalization, Hilbert--Burch linkage, and two-step completed-base formal-fibre mechanism of Sections~\ref{sec:prepare}--\ref{sec:two-cuts}.
  \item \emph{Ramified threefold methods.} The residual-intersection framework over independent coefficient rings and the comparison with completed-base coefficient rings draw inspiration from our ramified threefold work \cite[\S\S5--7 and 11]{PW2027Threefolds} (see also the Henselian exceptional threefold case in \cite[Theorem~5]{PW2026Hens3}). Unlike \cite{PW2027Threefolds}, which uses three-dimensional resolution in its finite \'etale comparison, the present proof moves codimension-two supports directly in \(H(A,D)\) and requires only Lipman's two-dimensional resolution criterion.
  \item \emph{Regular local approximation.} Feld \cite[Theorem~1.1 and Corollary~5.1]{Feld2026} establishes regular approximation of any Noetherian regular local ring as a filtered colimit of regular local rings essentially of finite type over \(\mathbb{Z}\) (and hence excellent). Crucially, that approximation gives no upper bound \(\dim A_i\le 5\) on the approximating rings, so it does not allow one to deduce Theorem~\ref{thm:main} from the excellent five-dimensional theorem \cite[Theorem~1.1]{WP2026Exc5}. Even if one combines \cite{Feld2026} with the all-dimensional arithmetic-index result \cite[Theorem~1.2]{WP2026Exc5}, one could at best approach the reduced-norm equality when \(p\nmid\ind(D_F)\) by spreading the algebra, the norm witness, and a generic right ideal to a finite stage; the unrestricted wild-index case \(p\mid\ind(D_F)\) and full stable \(\SK\) surjectivity over arbitrary non-excellent fourfolds remain outside that combination.
\end{itemize}

Table~\ref{tab:comparison} summarizes the boundaries of the principal results in this area. None of the cited preprints \cite{Guo2026,Liu2026,Feld2026,WP2026Exc5,PW2026Unb,PW2026Hens3,PW2027Threefolds} is used as a theorem input; the proof below is self-contained given standard commutative algebra, Quillen's localization and resolution theorems \cite{Quillen1973,Weibel2013}, and Lipman's surface-resolution criterion \cite{Lipman1978,Stacks0BGP}.

\begin{table}[t]
\centering
\small
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{0.27\textwidth}>{\raggedright\arraybackslash}p{0.34\textwidth}>{\raggedright\arraybackslash}p{0.33\textwidth}@{}}
\toprule
Source & Scope relevant here & Boundary relative to Theorem~\ref{thm:main} \\
\midrule
Colliot-Th\'el\`ene--Ojanguren \cite{CTO1992}, \S5 & Support-filtration reduction for \(\SL_1(D)\); \(\dim A\le 2\). & Establishes the reduction \(J=0\Rightarrow U_D=1\); effacement proved up to \(\dim 2\). \\
Panin--Suslin \cite{PS1997}, Panin \cite{Panin2003} & Azumaya Gersten and reduced norms in equal characteristic. & Requires \(A\) to contain a field. \\
Fedorov--Panin \cite{FP2015}, Panin \cite{Panin2020} & General reductive groups over regular local rings containing a field. & Excludes mixed characteristic \((0,p)\). \\
\v{C}esnavi\v{c}ius \cite{Ces2022}, \v{C}esnavi\v{c}ius--Fedorov \cite{CF2025}, Liu \cite{Liu2026} & Unramified mixed characteristic (quasi-split, isotropic, and general over Dedekind bases). & Excludes ramification \(p\in\mathfrak{m}^2\), where \(A/pA\) is singular. \\
Panin \cite{Panin2025}, Thms.~3.1--3.2, Prop.~5.2 & \(\SL_1(D)\) in unramified mixed char.\ and geometrically regular DVR bases. & Closest published mixed-char.\ \(\SL_1(D)\) precursor; excludes ramified bases. \\
Guo \cite{Guo2026}, Thm.~1.1 & Quasi-split reductive groups over arbitrary regular local surfaces. & Restricted to dimension \(2\) and quasi-split groups. \\
Wu--Peng \cite{WP2026Exc5}, Peng--Wu \cite{PW2026Unb} & \(\SL_1(D)\) and \(\SK\) over excellent \(\dim\le 5\), plus \(p\nmid\ind\) over finite-type \(\mathbb{Z}_{(p)}\) bases. & Assumes excellence (or regular local maps from excellent bases of \(\dim\le 5\)). \\
Feld \cite{Feld2026}, Thm.~1.1, Cor.~5.1 & Filtered-colimit approximation by regular local rings of finite type over \(\mathbb{Z}\). & Supplies no dimension bound \(\dim A_i\le 5\); does not resolve wild \(p\mid\ind(D_F)\). \\
Theorem~\ref{thm:main} (this work) & \(\SL_1(D)\) and stable \(\SK\) over arbitrary \(4\)-dimensional regular local rings. & No excellence, Nagata, Henselian, or index restriction; restricted to \(\SL_1(D)\) and \(\dim 4\). \\
\bottomrule
\end{tabular}
\caption{Comparison of hypotheses and scope with prior results on Grothendieck--Serre and reduced norms.}\label{tab:comparison}
\end{table}

\section{The torsion Grothendieck group and simple representatives}\label{sec:group}

Write \(S=\Spec A\) and \(k=A/\mathfrak{m}\). All modules with an algebra action are right modules. Recall
\[
  H(A,D)=K_0\{\text{finite }D\text{-modules torsion over }A\},
\]
the Grothendieck group of the abelian category \(\mathcal{M}^1\), with relations from short exact sequences. Let \(J=J(A,D)\subset H(A,D)\) be the subgroup generated by modules whose support has codimension at least two. The bulk of the paper (Sections~\ref{sec:group}--\ref{sec:two-cuts}) is devoted to proving \(J=0\).

For a projective \(A\)-scheme \(Y\) with empty generic fibre and a coherent \(D_Y\)-module \(B\), put
\[
  e_Y(B)=\sum_{i\ge 0}(-1)^i\bigl[H^i(Y,B)\bigr]\in H(A,D).
\]
The same notation applies to a bounded complex of coherent \(D_Y\)-modules supported over a proper closed subset of \(S\), using hypercohomology. Proper direct image, the Leray spectral sequence, and flat base change yield composition, additivity on exact triangles, and compatibility with flat pullback for these classes. A \emph{\(D_Y\)-bundle} means a locally projective finite \(D_Y\)-module; equivalently, by separability of Azumaya algebras, a \(D_Y\)-module that is locally free of finite rank over \(\mathcal{O}_Y\).

At a prime \(v\in S\) of height \(j\), any finite \(D\)-module supported in codimension at least \(j\) has a finite length \(\lambda_v\) over \(D_{A_v}\). Its composition factors are all isomorphic to the unique simple right module of the central simple algebra \(D_{\kappa(v)}\). Modulo modules of codimension at least \(j+1\), its class in \(H(A,D)\) equals the sum over height-\(j\) primes \(v\) of \(\lambda_v\) times the class of any chosen \(D_{A/v}\)-lattice of the simple \(D_{\kappa(v)}\)-module. Indeed, given a nonzero module \(N\) supported in codimension \(\ge j\) with \(\lambda_v(N)>0\), take a simple submodule of \(N_v\), pull it back into the \(v\)-torsion submodule \(\operatorname{Ann}_N(v)\), and pass to the quotient. The pulled-back submodule maps to a \(D_{A/v}\)-lattice of the simple module with kernel and cokernel supported on a proper closed subset of \(V(v)\). Two such lattices have the same class modulo smaller supports by comparing each with their intersection. Induction on \(\sum_{\htp v=j}\lambda_v\) establishes the decomposition, and the same argument applies to virtual differences.

Write \(i_v=\ind(D_{\kappa(v)})\). The unique simple right \(D_{\kappa(v)}\)-module has ordinary \(\kappa(v)\)-dimension \(n i_v\). It is isomorphic to a minimal right ideal of \(D_{\kappa(v)}\), and hence appears as the fibre of the tautological bundle \(B\) at a \(\kappa(v)\)-point of the generalized Severi--Brauer scheme
\[
  X=\SB_{i_v}(D),
\]
which parametrizes right ideals of \(D\) that are locally direct summands of ordinary rank \(n i_v\). This scheme is smooth and projective over \(S\) with geometrically integral fibres, as follows by splitting \(D\) \'etale locally and passing to the Grassmannian. More generally, the parameter scheme of locally free right-module quotients of \(D^b\) of fixed admissible rank has the same properties: the right-action condition is closed in the ordinary Grassmannian, and the split description follows by Morita equivalence.

We repeatedly use the following consequence of the length decomposition. If an integral projective model \(Y\) over \(V(v)\) has generic fibre \(\Spec\kappa(v)\) and carries a morphism \(Y\to X\) inducing the chosen \(\kappa(v)\)-point, then \(e_Y(B|_Y)\) represents a lattice of the simple \(D_{\kappa(v)}\)-module modulo modules of strictly smaller support, as is seen upon localizing at \(v\). When the generic fibre is finite of larger degree, we retain the entire module over \(\kappa(v)\) with its actual multiplicity. In codimensions \(j>1\), all length comparisons are performed on displayed virtual modules \emph{before} mapping into \(H(A,D)\); they require no well-defined height-\(j\) length function on \(H(A,D)\) itself.

\section{Coefficient extensions, specialization, and universal cuts}\label{sec:cuts}

For a finite tuple of indeterminates \(T\), write
\[
  A(T)=A[T]_{\mathfrak{m}A[T]}.
\]
This is a flat regular local extension of \(A\) of dimension four with residue field \(k(T)\). Iterating the construction amounts to adjoining one combined tuple of variables. Any prime of \(A(T)\) lying over \(v\in S\) has height at least \(\htp v\) plus its height in the polynomial fibre, by concatenating prime chains; in particular, a prime of the same height as \(v\) must equal \(vA(T)\), and the unique prime lying over \(\mathfrak{m}\) is the closed point \(\mathfrak{m}A(T)\).

\begin{lemma}[Specialization]\label{lem:specialization}
The flat pullback map \(H(A,D)\to H(A(T),D_{A(T)})\) is injective.
\end{lemma}

\begin{proof}
Suppose \(\alpha\in H(A,D)\) maps to zero in \(H(A(T),D_{A(T)})\). A witness to this vanishing involves finitely many modules, morphisms, isomorphisms, and short exact sequences. Clearing denominators and annihilating the finitely generated obstructions to exactness spreads all data to \(A[T,1/g]\) for a single polynomial \(g\in A[T]\) whose residue \(\bar{g}\in k[T]\) is nonzero. After this shrinking, each appearing module is annihilated by some nonzero polynomial in \(A[T]\).

We specialize \(T\) to a tuple where \(g\) becomes a unit and every annihilator polynomial remains nonzero. For each nonzero annihilator polynomial, inspect the coefficients in its lowest nonzero \(\mathfrak{m}\)-adic graded piece and apply a \(k\)-linear functional nonzero on at least one of those coefficients; this yields a nonzero residue polynomial over \(k\). When \(k\) is infinite, choose a tuple in \(k\) avoiding the vanishing locus of \(\bar{g}\) and of these finitely many nonzero residue polynomials, and set \(A'=A\). When \(k\) is finite, by the polynomial root bound there exists such a tuple over the field extension of \(k\) of degree \(d\) for every sufficiently large \(d\). Lift each such residue extension by adjoining a root of a monic lift of a separable irreducible polynomial over \(k\); the resulting finite free \(A\)-algebra \(A'\) is local \'etale over \(A\), hence a regular local domain whose \(\mathfrak{m}\)-adic graded pieces base change faithfully to its residue field by flatness.

Over \(A'\), lift the chosen residue tuple to a tuple \(a\) in \(A'\) and specialize via the Euler characteristic of the Koszul complex on \(T-a\). The homology of this Koszul complex is annihilated by \(T-a\), hence is finitely generated over \(A'[T,1/g]/(T-a)\cong A'\), and is \(A'\)-torsion by the annihilator conditions. The long exact sequence in homology preserves every short exact sequence relation. For any module originally pulled up from \(A\), successive monic substitution and localization leave only degree-zero homology, recovering its pullback to \(A'\). Finally, restriction of scalars along \(A\to A'\) preserves torsion because \(A'\otimes_A F\) is a field, and multiplies the original class \(\alpha\) by the free rank \([A':A]\). Thus \([A':A]\alpha=0\) in \(H(A,D)\). Over infinite \(k\) we have \([A':A]=1\); over finite \(k\), applying the construction to two consecutive sufficiently large degrees \(d\) and \(d+1\) yields \(d\alpha=(d+1)\alpha=0\), hence \(\alpha=0\).
\end{proof}

We recall the dimension conventions used below. Since every regular local ring is universally catenary, the dimension formula gives, at any closed point of an integral projective model \(Y\) over \(S\) with image \(V(v)\), local dimension
\[
  \dim(A/v)+\trdeg_{\kappa(v)}k(Y).
\]
Closed points lie over \(\mathfrak{m}\) with finite residue extensions. Thus relative dimension counts inside smooth projective ambients give actual dimensions at closed points, and base change to \(A(T)\) preserves integrality and dimension for each irreducible component. Throughout, we write ``lci'' for locally a complete intersection over the base (allowing nonflat morphisms); for a closed embedding into a smooth ambient this is equivalent to a regular immersion, and is independent of the chosen smooth embedding by the graph criterion. Any regular scheme embedded in a regular ambient is a regular immersion, since the kernel of a surjection of regular local rings is generated by part of a regular system of parameters.

Let \(M\) be a smooth projective \(S\)-scheme of relative dimension \(c\) with geometrically integral fibres. Let \(Y\subset M\) be a closed subscheme of pure dimension \(a\le 2\), and set
\[
  r=c+4-a.
\]
Choose a very ample line bundle \(L\) on \(M\) and an integer \(h\ge 1\) large enough that \(\mathcal{I}_Y L^h\) is generated by finitely many global sections \(s^{(1)},\dots,s^{(N)}\). Over \(A(T)\), form \(r\) independent linear combinations \(s_1,\dots,s_r\) of \(s^{(1)},\dots,s^{(N)}\) using disjoint blocks of indeterminates from \(T\), and let \(Z\subset M_{A(T)}\) be their common zero scheme. (We suppress base-change subscripts on \(M\) and \(L\) where clear.)

\begin{proposition}\label{prop:universal-cut}
In the setting above:
\begin{enumerate}
  \item Off \(Y_{A(T)}\), the universal intersection before localizing in \(T\) is a vector bundle over \(M\setminus Y\); hence \(Z\setminus Y_{A(T)}\) is empty or regular and integral, and the \(r\) equations form a regular sequence there.
  \item The \(r\) equations form a regular sequence everywhere on \(Z\), which is pure of dimension \(a\) without embedded primes.
  \item Over the generic fibre \(M_F\), any \(c+1\) independent linear combinations of the generating list (or of a mixed list including fresh unrestricted sections of \(L^h\)) have empty common zero scheme.
  \item For every \(D_M\)-bundle \(P\),
  \begin{equation}\label{eq:ez-zero}
    e_Z(P|_Z)=0 \qquad\text{in }H(A(T),D_{A(T)}).
  \end{equation}
\end{enumerate}
\end{proposition}

\begin{proof}
(1) On an open chart of \(M\setminus Y\) where some generator \(s^{(j)}\) is nowhere vanishing, we may eliminate the \(j\)-th coefficient in each of the \(r\) independent linear blocks. Hence the universal intersection before localization is a vector bundle over the regular integral scheme \(M\setminus Y\), cut out by a regular sequence. Localization in \(T\) yields either the empty scheme or a regular integral scheme of codimension \(r\).

(2) Every irreducible component of \(Z\) contained in \(Y_{A(T)}\) has dimension at most \(a\), whereas every component meeting \(M_{A(T)}\setminus Y_{A(T)}\) has codimension \(r\) by (1), hence dimension \((c+4)-r=a\). Since \(M_{A(T)}\) is regular (in particular Cohen--Macaulay), Krull's height theorem shows that \(s_1,\dots,s_r\) form a regular sequence at every point of \(Z\); thus \(Z\) is pure of dimension \(a\) and has no embedded primes.

(3) On \(M_F\) the scheme \(Y_F\) is empty (as \(a\le 2\) and \(Y\) is supported over a proper closed subset of \(S\)), so the generating list has no base locus on \(M_F\). Vanishing of \(c+1\) independent sections at a fixed geometric point of \(M_F\) imposes \(c+1\) independent linear conditions in coefficient space, while the points of \(M_F\) vary in dimension \(c\). By incidence, the common zero scheme over the generic fibre is empty; the same argument applies to mixed lists containing fresh unrestricted sections of \(L^h\).

(4) Replace the \(r\) sections one by one with fresh unrestricted independent global sections of \(L^h\), introducing auxiliary coefficient variables. Because \(a\le 2\), we have \(r-1=c+3-a\ge c+1\). At each replacement step, the remaining \(r-1\) common sections therefore have empty zero locus on the generic fibre by (3), so their Koszul complex \(C\) is exact on the generic fibre. By the mapping-cone description of the full Koszul complex, the Euler class of the full list equals
\[
  e_M(P\otimes C)-e_M(P\otimes C\otimes L^{-h}),
\]
where both terms lie in the torsion group \(H\) because \(C\) has torsion cohomology. This difference depends only on the \(r-1\) common sections and not on the section being replaced. After all \(r\) replacements, the unrestricted list of \(r\ge c+2>c\) independent sections misses the entire closed fibre \(M_k\) by incidence, hence has empty common zero scheme over the local base by properness. On the other hand, the original Koszul complex resolves \(\mathcal{O}_Z\) by (2). Specializing away the auxiliary variables via Lemma~\ref{lem:specialization} proves \eqref{eq:ez-zero}.
\end{proof}

\section{Residual relations and termination on local complete intersections}\label{sec:lci}

We argue simultaneously over all four-dimensional regular local rings and all Azumaya algebras by induction on the support dimension \(a\in\{0,1,2\}\). At stage \(a\), assume as our induction hypothesis that every finite \(D\)-module supported in dimension strictly less than \(a\) has class zero in \(H(A,D)\), over every four-dimensional regular local ring \(A\) and Azumaya \(A\)-algebra \(D\). Under this hypothesis, two Euler classes of dimension at most \(a\) coincide in \(H(A,D)\) whenever their lengths at all primes of height \(4-a\) agree. Because \(A(T)\) is again a four-dimensional regular local ring, the induction hypothesis applies equally over all coefficient extensions of Section~\ref{sec:cuts}.

Suppose \(Y\subset M\) as in Section~\ref{sec:cuts} is a regular immersion of codimension \(r\) at each of its generic points. For the \(r\) universal cuts defining \(Z\subset M_{A(T)}\), let \(Y^+\) denote the scheme-theoretic closure in \(M_{A(T)}\) of \(Z\setminus Y_{A(T)}\). By Proposition~\ref{prop:universal-cut}(1), \(Y^+\) is either empty or integral of dimension \(a\).

\begin{lemma}[Residual relation]\label{lem:residual}
Under the induction hypothesis at stage \(a\), for every \(D_M\)-bundle \(P\),
\begin{equation}\label{eq:residual}
  e_{Y_{A(T)}}(P)+e_{Y^+}(P)=0 \qquad\text{in }H(A(T),D_{A(T)}).
\end{equation}
Here and throughout, restriction of a bundle to the indicated subscheme is understood.
\end{lemma}

\begin{proof}
Localize at primes \(w\) of \(A(T)\) of height \(4-a\). Any such prime meeting \(Y_{A(T)}\) extends a prime \(v\) of \(A\) of the same height \(4-a\), by the height bound of Section~\ref{sec:cuts} and the bound \(\dim Y\le a\). Over \(v\), the fibre of \(Y\) is finite by the dimension formula. At each of the finitely many generic points of \(Y\) lying above \(v\), the ideal \(\mathcal{I}_Y\) is generated by \(r\) elements by hypothesis. On the \(r\)-dimensional space of minimal generators modulo the local maximal ideal, the \(r\) independent combinations have determinant equal to a nonzero polynomial in the new coefficients, which remain algebraically independent over the finite residue extension at the generic point. By Nakayama's lemma, the \(r\) sections generate \(\mathcal{I}_{Y_{A(T)}}\) at every such point. Hence \(Z\) coincides scheme-theoretically with \(Y_{A(T)}\) in a neighbourhood of these generic points, and coincides with \(Y^+\) off \(Y_{A(T)}\). Therefore \(e_Z(P)\) and \(e_{Y_{A(T)}}(P)+e_{Y^+}(P)\) have identical lengths at every prime of height \(4-a\) (even if \(Y\) is nonreduced). Applying \eqref{eq:ez-zero} and the induction hypothesis gives \eqref{eq:residual}, with exact coefficient \(1\) on the original class.
\end{proof}

\begin{lemma}[Local complete intersection case]\label{lem:lci}
Under the induction hypothesis at stage \(a\), if \(Y\) is a projective lci \(A\)-scheme of dimension at most \(a\), then \(e_Y(Q)=0\) in \(H(A,D)\) for every \(D_Y\)-bundle \(Q\). If \(Y\) is regular, the same holds for every coherent \(D_Y\)-module.
\end{lemma}

\begin{proof}
Work one connected component at a time. In a projective embedding, the conormal rank of a regular immersion is locally constant, so each connected component is pure dimensional; components of dimension \(<a\) already vanish by the induction hypothesis, so we may assume \(Y\) is pure of dimension \(a\). Twisting by a sufficiently ample line bundle, Serre's theorem realizes \(Q(l)\) as a quotient of \(D_Y^b\). The classifying morphism to the smooth projective right-module Grassmannian of Section~\ref{sec:group}, combined with a projective embedding of \(Y\), realizes \(Y\) as a closed subscheme of a smooth projective \(A\)-scheme \(M\) of relative dimension \(c\). Twisting the universal quotient by the inverse projective twist yields a \(D_M\)-bundle \(P\) extending \(Q\). By the graph criterion, \(Y\hookrightarrow M\) is a regular immersion of codimension \(r=c+4-a\).

Let \(b:\widetilde{M}\to M\) be the blowup of \(M\) along \(Y\), with exceptional divisor \(E\). The pullbacks of the \emph{full original finite generating list} \(s^{(1)},\dots,s^{(N)}\) of \(\mathcal{I}_Y L^h\) (from Section~\ref{sec:cuts}), divided by the local equation of \(E\), generate the line bundle \(b^*L^h(-E)\) everywhere on \(\widetilde{M}\). The blowup \(\widetilde{M}\) is lci over \(S\), and \(E\) is a projective \((r-1)\)-bundle over \(Y\). Indeed, locally where \(\mathcal{I}_Y=(u_1,\dots,u_r)\) for a regular sequence, the first blowup chart has equations \(u_j-t_j u_1\) (\(2\le j\le r\)); appending \(u_1\) yields a regular sequence along the exceptional locus by change and permutation of generators, so there is no \(u_1\)-torsion, verifying the chart description even when \(Y\) is singular.

Over \(A(T)\), let \(W\subset \widetilde{M}_{A(T)}\) be the common zero scheme of the \(r\) independent linear combinations of these divided sections (corresponding to \(s_1,\dots,s_r\)). Because the full divided list generates \(b^*L^h(-E)\) everywhere, coefficient elimination on \(\widetilde{M}\) shows that \(W\) is lci and either empty or pure of dimension \(a\). On the exceptional divisor \(E\), the same vector-bundle incidence shows that the additional equation of \(E\) remains regular, so \(W\cap E\) has dimension at most \(a-1\). The morphism \(W\to M_{A(T)}\) agrees with \(Y^+\) away from \(Y_{A(T)}\), and over every height-\((4-a)\) generic point of \(Y\) the \(r\) independent linear equations miss \(\mathbf{P}^{r-1}\). Consequently \(e_W(b^*P)=e_{Y^+}(P)\) by the same length test as in Lemma~\ref{lem:residual}.

Let \(t=\dim Y_k\). The closed fibre \(\widetilde{M}_k\) has dimension at most \(\max(c,t+r-1)\). On any projective scheme over a field, cutting by \(r\) independent linear combinations from a globally generated linear system lowers the dimension bound by \(r\) (with a negative bound meaning emptiness), as follows by projecting the vector-bundle incidence to coefficient space. Hence
\[
  \dim W_{k(T)} \le \max(c-r, t-1) \le t-1,
\]
since \(c-r=a-4\le -2<0\). An empty closed fibre forces \(W=\varnothing\) by properness. Induction on \(t\) via \eqref{eq:residual} and Lemma~\ref{lem:specialization} proves \(e_Y(Q)=0\) for every \(D_Y\)-bundle \(Q\).

Finally, if \(Y\) is regular, any coherent \(D_Y\)-module admits a finite resolution by \(D_Y\)-bundles: take successive surjections from finite direct sums of twists of \(D_Y\); the uniform upper bound on the global dimensions of the regular local rings of \(Y\) makes a sufficiently high syzygy locally free over \(\mathcal{O}_Y\), hence a \(D_Y\)-bundle by separability of \(D\). Additivity of \(e_Y\) completes the proof.
\end{proof}

At \(a=0\), the closed point \(\Spec k\) is regular and every simple \(D_k\)-module is a bundle there. Lemma~\ref{lem:lci} and d\'evissage therefore establish the induction base \(a=0\).

\section{Recovering a regular projective model from the puncture}\label{sec:recovery}

Let \(U=S\setminus\{\mathfrak{m}\}\) denote the punctured spectrum of \(A\), and let \(\widehat{A}\) be the \(\mathfrak{m}\)-adic completion of \(A\).

\begin{proposition}\label{prop:recovery}
Assume the induction hypothesis at stage \(a\in\{1,2\}\). Let \(Y\) be an integral projective \(A\)-scheme of dimension \(a\) that is finite over the puncture \(U\), with image \(V(v)\) of dimension \(a\), such that
\begin{equation}\label{eq:puncture-reg}
  (Y\times_A\widehat{A})\big|_{\Spec\widehat{A}\setminus\{\widehat{\mathfrak{m}}\}}
  \quad\text{is a regular scheme.}
\end{equation}
Then \(e_Y(Q)=0\) in \(H(A,D)\) for every \(D_Y\)-bundle \(Q\).
\end{proposition}

\begin{proof}
Set \(C_0=\Gamma(Y,\mathcal{O}_Y)\). Since \(Y\) is integral and projective over \(A\), proper coherent direct image implies that \(C_0\) is a domain and a finitely generated \(A\)-module (requiring no Nagata assumption). The kernel of \(A\to C_0\) is the prime \(v\). Because \(Y\to S\) is finite over \(U\), \(\Spec C_0\) agrees with \(Y\) over \(U\); in particular, \(\Frac(C_0)=k(Y)\) is finite over \(\kappa(v)\), and every maximal ideal of \(C_0\) has local dimension \(a\) by the dimension formula.

\medskip
\noindent\emph{Case \(a=1\) (curves).}
Every fibre of \(Y\to S\) has dimension zero, so \(Y\) is finite over \(S\) and \(Y=\Spec C_0\). The \(\mathfrak{m}\)-adic completion \(\widehat{C}_0=C_0\otimes_A\widehat{A}\) is a finite product of one-dimensional complete Noetherian local rings. Each local factor has depth one by flat completion of a one-dimensional domain and is reduced at its minimal primes by \eqref{eq:puncture-reg}; hence \(\widehat{C}_0\) is reduced. Because complete Noetherian local rings are excellent \cite[Tag~07QW]{Stacks07QW}, the normalization \(\overline{\widehat{C}_0}\) is finite over \(\widehat{C}_0\), so the quotient \(\overline{\widehat{C}_0}/\widehat{C}_0\) has finite length.

Let \(C'\) be any finite birational \(C_0\)-subalgebra of \(k(Y)\). By flatness of \(C_0\to\widehat{C}_0\), nonzero elements of \(C_0\) remain nonzerodivisors in \(\widehat{C}_0\), and elements integral over \(C_0\) remain integral over \(\widehat{C}_0\); therefore \(C'\otimes_{C_0}\widehat{C}_0\) embeds into \(\overline{\widehat{C}_0}\). Since completion preserves finite lengths over the semilocal ring \(C_0\), we obtain a uniform bound
\[
  \ell_{C_0}(C'/C_0)=\ell_{\widehat{C}_0}\bigl((C'\otimes_{C_0}\widehat{C}_0)/\widehat{C}_0\bigr)
  \le \ell_{\widehat{C}_0}\bigl(\overline{\widehat{C}_0}/\widehat{C}_0\bigr)<\infty.
\]
Hence any increasing chain of finite birational extensions stabilizes, so the normalization \(\widetilde{C}_0\) of \(C_0\) is finite over \(C_0\). Being a normal one-dimensional Noetherian scheme, \(W=\Spec\widetilde{C}_0\) is regular and projective (in fact finite) over \(S\).

\medskip
\noindent\emph{Case \(a=2\) (surfaces).}
Choose a regular sequence \(u,w\in v\) of length two (possible since \(\operatorname{grade}(v)=\htp v=2\) in the regular local ring \(A\)), and set \(B=A/(u,w)\), a two-dimensional Gorenstein local ring. Writing \(M^*=\Hom_B(M,B)\), define the \(B\)-module \(C=C_0^{**}\).

At every nonclosed prime \(\mathfrak{q}\) in the support of \(C_0\), the localization \((C_0)_{\mathfrak{q}}\) is maximal Cohen--Macaulay over \(B_{\mathfrak{q}}\): if \(\dim B_{\mathfrak{q}}=0\) there is no depth condition, while if \(\dim B_{\mathfrak{q}}=1\) any nonzero element of \(\mathfrak{q}/v\) acts injectively on the domain \(C_0\). Because \(B_{\mathfrak{q}}\) is Gorenstein, canonical biduality holds there. Indeed, in dimension one, choose a common regular parameter \(\pi\); over the Artin Gorenstein quotient \(B_{\mathfrak{q}}/(\pi)\), duality is exact and biduality holds. A free resolution of \((C_0)_{\mathfrak{q}}\) reduces modulo \(\pi\) to a free resolution; the long exact \(\Ext\) sequence and Nakayama's lemma yield vanishing of \(\Ext^i_{B_{\mathfrak{q}}}((C_0)_{\mathfrak{q}},B_{\mathfrak{q}})\) for \(i>0\) and compatibility of duals with reduction modulo \(\pi\). The dual is also \(\pi\)-torsion-free, so biduality over \(B_{\mathfrak{q}}\) follows by Nakayama, using \(\pi\)-regularity on the double dual to verify injectivity.

At the closed point, choosing a finite free presentation \(B^{m_1}\to B^{m_0}\to C_0^*\to 0\) exhibits \(C=\ker(B^{m_0*}\to B^{m_1*})\) as a second syzygy over the two-dimensional Cohen--Macaulay ring \(B\), whence \(\operatorname{depth}_B(C)\ge 2\). By the depth-two extension criterion across the closed point, \(C\) identifies canonically with the ring of regular functions \(\Gamma(\Spec C_0\setminus V(\mathfrak{m}C_0),\mathcal{O})\). This endows \(C\) with a finite \(A\)-algebra structure as a subring of \(k(Y)\) containing \(C_0\) and agreeing with \(C_0\) over \(U\).

The completion \(\widehat{C}=C\otimes_A\widehat{A}\) is a finite product of two-dimensional complete local rings, each having depth at least two at its closed point by flat base change and regular off its closed point by \eqref{eq:puncture-reg}. Serre's \(R_1+S_2\) criterion implies that every local factor of \(\widehat{C}\) is normal. Normality descends from \(\widehat{C}\) to \(C\) by faithful flatness (for any \(x\in k(Y)\) integral over \(C\), the ideal \((C:_C x)\) expands to the unit ideal in \(\widehat{C}\) and hence equals \(C\)).

Thus \(\Spec C\) is an integral normal Noetherian surface that is regular outside its finitely many closed points (by \eqref{eq:puncture-reg} and flat descent of regularity) and whose completions at those closed points are normal. By Lipman's surface desingularization theorem \cite[p.~151]{Lipman1978}, specifically in the criterion form \cite[Tag~0BGP, (4)\(\Rightarrow\)(3)]{Stacks0BGP}, \(\Spec C\) admits a regular proper birational model \(W\to\Spec C\) obtained by a finite sequence of normalized blowups. We verify that \(W\) is projective over \(S\): let \(X'\to\Spec C\) be the first ordinary blowup prior to normalization. The induced morphism \(f:W\to X'\) is proper and birational, and on every affine open of \(X'\) any element of \(k(Y)\) integral over its coordinate ring lies in the local rings of \(W\) by normality of \(W\). Thus the normalization sheaf of \(\mathcal{O}_{X'}\) embeds inside the coherent sheaf \(f_*\mathcal{O}_W\), hence is finite by Noetherianity of \(X'\). Repeating at each stage shows that every normalization morphism in the sequence is finite; since ordinary blowups and finite morphisms are projective, \(W\) is projective over \(S\).

\medskip
\noindent\emph{Conclusion in both dimensions.}
In either case \(a\in\{1,2\}\), we have constructed an integral regular projective \(A\)-scheme \(W\) of dimension \(a\) whose function field over \(V(v)\) equals \(k(Y)\). Extend the generic \(D_{k(Y)}\)-module \(Q_{k(Y)}\) to a coherent \(D_W\)-module \(\mathcal{F}\) by taking the \(D_W\)-submodule of the constant rational sheaf \(Q_{k(Y)}\) generated by a finite set of \(D_{k(Y)}\)-generators; this is coherent as a quotient of a finite free \(D_W\)-module inside a quasi-coherent sheaf on a Noetherian scheme. Localizing at \(v\), the Euler classes \(e_W(\mathcal{F})\) and \(e_Y(Q)\) have the same length (including residue degree), while all other height-\((4-a)\) lengths vanish. By Lemma~\ref{lem:lci} (applied to the regular scheme \(W\)) and the induction hypothesis, \(e_Y(Q)=e_W(\mathcal{F})=0\) in \(H(A,D)\).
\end{proof}

\section{The first move for curves and formal-fibre transfer}\label{sec:curves}

We now record how to verify condition \eqref{eq:puncture-reg} without assuming that \(A\to\widehat{A}\) has regular fibres. Given a base four-dimensional regular local ring \(A_0\) and successive tuples of indeterminates \(T_1,\dots,T_i\), put
\begin{equation}\label{eq:ai-bi}
  A_i=A_0(T_1,\dots,T_i),
  \qquad
  B_i=\widehat{A}_0(T_1,\dots,T_i).
\end{equation}
For each \(i\), the natural local homomorphism \(A_i\to B_i\) is flat and induces an isomorphism on completions \(\widehat{A}_i\xrightarrow{\sim}\widehat{B}_i\), as is seen directly by reducing modulo every power of the maximal ideal. Because \(\widehat{A}_0\) is complete Noetherian, each \(B_i\) is an \emph{excellent} regular local ring \cite[Tag~07QW]{Stacks07QW}; in particular, \(B_i\to\widehat{B}_i\) is a regular homomorphism, so base change along \(B_i\to\widehat{B}_i\) preserves regularity on any regular open subscheme. Moreover, the preimage of the puncture of \(A_i\) in \(\Spec B_i\) and \(\Spec\widehat{B}_i\) is the puncture, since maximal ideals extend to maximal ideals. Crucially, to establish regularity over \(B_i\) on the locus where a universal cut avoids its centre, we first base change from \(A_{i-1}\) to \(B_{i-1}\) and then apply coefficient elimination (Proposition~\ref{prop:universal-cut}(1)) over the smooth ambient over the regular ring \(B_{i-1}\).

\begin{proposition}\label{prop:curves}
Every finite \(D\)-module supported in dimension at most one has class zero in \(H(A,D)\).
\end{proposition}

\begin{proof}
Having already established the base \(a=0\) in Section~\ref{sec:lci}, let \(a=1\) and let \(v\in S\) be a height-three prime. By Section~\ref{sec:group}, it suffices to kill \(e_Y(B|_Y)\), where \(Y\subset X=\SB_{i_v}(D)\) is the graph closure of a \(\kappa(v)\)-point representing the simple \(D_{\kappa(v)}\)-module and \(B\) is the tautological bundle on \(X\). Here \(Y\) is integral of dimension one and finite over \(S\).

Apply the universal cut of Section~\ref{sec:cuts} with \(M=X\), \(c=\dim(X/S)\), and \(r=c+3\), obtaining \(Z\) and the residual closure \(Y^+\subset X_{A_1}\) over \(A_1=A(T_1)\). The unique nonclosed prime of \(A_1\) meeting \(Y_{A_1}\) is \(vA_1\). Since the local ring of \(Y\) at its generic point is a field, the \(r\) independent sections generate the entire ideal of \(Y_{A_1}\) along its generic point; hence \(Y^+\) is disjoint from \(Y_{A_1}\) over the puncture of \(A_1\). If \(Y^+\) is empty or supported entirely over the closed point of \(A_1\), then \(e_{Y^+}(B)=0\) by the \(a=0\) base case. Otherwise \(Y^+\) is an integral curve dominating a one-dimensional closed subscheme of \(\Spec A_1\), hence finite over \(A_1\). Over \(B_1=\widehat{A}(T_1)\), the off-centre elimination of Proposition~\ref{prop:universal-cut}(1) makes \((Y^+)_{B_1}\) regular over the puncture of \(B_1\), and excellence of \(B_1\) transfers regularity to \(\widehat{B}_1=\widehat{A}_1\), establishing \eqref{eq:puncture-reg}. Proposition~\ref{prop:recovery} kills \(e_{Y^+}(B)\), and Lemma~\ref{lem:residual} together with Lemma~\ref{lem:specialization} kills \(e_Y(B)\).
\end{proof}

\section{Preparing a surface without normalizing its curves}\label{sec:prepare}

We now enter stage \(a=2\), assuming the induction hypothesis for dimensions \(<2\) established by Proposition~\ref{prop:curves}. Fix a height-two prime \(v\in S\) and a point of \(X(\kappa(v))\) representing the simple \(D_{\kappa(v)}\)-module, where \(X=\SB_{i_v}(D)\). Put \(V=\Spec(A/v)\). Clearing denominators in \(A/v\) gives homogeneous projective coordinates for this point in a projective embedding of \(X\); their ideal in \(A/v\) is nonzero, hence fails to be invertible at only finitely many closed points of the punctured surface \(V\cap U\) (its zero locus there is zero-dimensional and Noetherian).

To resolve the indeterminacy of \(V\cap U\dashrightarrow X\) without assuming that one-dimensional local domains in \(A\) have finite normalization, we use the following elementary principalization lemma for a \emph{fixed} nonzero ideal.

\begin{lemma}[Fixed-ideal principalization on a curve]\label{lem:principalize}
Let \(C\) be a one-dimensional Noetherian local domain and let \(0\ne I\subset C\) be a nonzero ideal. Successively blowing up the closed points at which the strict transform of \(I\) is not invertible makes \(I\) invertible after finitely many steps.
\end{lemma}

\begin{proof}
If \(I\) is proper, pick a nonzero element \(z\in I\) and track the positive integer \(\ell_C(C/zC)\). Let \(\widetilde{Y}=\operatorname{Bl}_{\mathfrak{m}_C}(\Spec C)\). Since \(\widetilde{Y}\) is projective of dimension one with no vertical component, its closed fibre is a proper closed subset of dimension zero, hence finite; proper quasi-finite morphisms are finite, so \(\widetilde{Y}=\Spec B'\) for a finite birational semilocal domain \(B'\) over \(C\). The quotient \(B'/C\) has finite length over \(C\), so the kernel and cokernel of multiplication by \(z\) on \(B'/C\) have equal length. By the snake lemma applied to multiplication by \(z\) on \(0\to C\to B'\to B'/C\to 0\),
\begin{equation}\label{eq:colength}
  \sum_{\mathfrak{n}} [\kappa(\mathfrak{n}):\kappa(C)]\,
  \ell_{B'_{\mathfrak{n}}}(B'_{\mathfrak{n}}/z B'_{\mathfrak{n}})
  = \ell_C(C/zC),
\end{equation}
where \(\mathfrak{n}\) runs over the finitely many maximal ideals of \(B'\). At each \(\mathfrak{n}\), the pullback ideal \(\mathfrak{m}_C B'_{\mathfrak{n}}\) is principal, generated by a nonunit \(b\in\mathfrak{n}\). Dividing the transformed ideal \(IB'_{\mathfrak{n}}\) and the element \(z\) by \(b\) produces an element \(z/b\) in the reduced ideal \(b^{-1}IB'_{\mathfrak{n}}\) whose colength satisfies
\[
  \ell_{B'_{\mathfrak{n}}}\bigl(B'_{\mathfrak{n}}/(z/b)B'_{\mathfrak{n}}\bigr)
  = \ell_{B'_{\mathfrak{n}}}(B'_{\mathfrak{n}}/zB'_{\mathfrak{n}})
    - \ell_{B'_{\mathfrak{n}}}(B'_{\mathfrak{n}}/bB'_{\mathfrak{n}})
  < \ell_{B'_{\mathfrak{n}}}(B'_{\mathfrak{n}}/zB'_{\mathfrak{n}})
  \le \ell_C(C/zC),
\]
because \(\ell_{B'_{\mathfrak{n}}}(B'_{\mathfrak{n}}/bB'_{\mathfrak{n}})\ge 1\). Dividing by an invertible factor leaves invertibility of the ideal unchanged. Since the positive integer strictly decreases along every branch requiring further blowups and each blowup has finite branching, the process terminates in finitely many steps.
\end{proof}

Apply Lemma~\ref{lem:principalize} to the coordinate ideal on \(V\cap U\), always blowing up the corresponding closed point inside the \emph{regular ambient} \(U\) or its successive blowups. At each step, the strict transform of the surface agrees locally with the blowup of its one-dimensional local ring by the Rees-algebra description. The blown-up points lie in proper fibres over closed points of \(U\), hence are closed points of the regular ambient; blowing up a regular scheme at a closed point preserves regularity. After finitely many ambient point blowups we obtain a regular scheme \(W_U\) projective and birational over \(U\) in which the strict transform \(Y_U\) of \(V\cap U\) is finite over \(U\) and carries a morphism \(Y_U\to X\) extending the generic point over \(v\) (locally at each former indeterminacy point the coordinate ideal is now invertible and defines a morphism to projective space, which lands in the closed subscheme \(X\) by density).

Extend each ambient blowup to a projective blowup over \(S\) by taking the Zariski closure of its centre (no regularity is needed at the closed fibre). Embed the resulting projective \(S\)-scheme into \(\mathbf{P}^N_A\), and let \(Y\) be the closure of the graph of \(Y_U\to X\) inside the smooth projective ambient
\[
  M=\mathbf{P}^N_A\times_A X.
\]
Let \(P\) be the pullback to \(M\) of the tautological bundle \(B\) on \(X\). Then \(Y\) is an integral projective \(A\)-scheme of dimension two, finite over \(U\), and the top length of \(e_Y(P|_Y)\) at \(v\) equals \(1\).

Write \(c=\dim(M/S)\) and \(r=c+2\). At every point \(y\in Y\) lying over a height-three prime of \(A\), the ambient local ring \(L=\mathcal{O}_{M,y}\) is regular of dimension \(c+3\), and \(y\) is closed in its fibre over \(U\) by finiteness of \(Y_U\to U\). We claim that the ideal \(I=\mathcal{I}_{Y,y}\subset L\) contains \(c\) elements with linearly independent images in the cotangent space \(\mathfrak{n}/\mathfrak{n}^2\) of \(L\). Indeed, the regular ambient \(W_U\) has local dimension three at the image of \(y\) by birationality and the dimension formula, so its ideal in \(\mathbf{P}^N\) is locally generated by \(N\) regular parameters. In \(W_U\times_U X_U\), the graph of \(Y_U\to X_U\) supplies the remaining \(\dim(X/S)\) parameters: modulo the maximal ideal of the point of \(W_U\), the graph defines a rational point in a smooth fibre, so lifting relative parameters from the graph ideal yields \(\dim(X/S)\) additional elements independent in the fibre; flatness and smoothness over \(W_U\) imply linear independence of all \(c=N+\dim(X/S)\) elements in \(\mathfrak{n}/\mathfrak{n}^2\).

Consequently, at every point \(y\in Y\) over a height-three prime of \(A\), we may write a minimal generating set of \(I\) in the form
\begin{equation}\label{eq:local-form}
  I=(x_1,\dots,x_c,g_1,\dots,g_b),
\end{equation}
where \(x_1,\dots,x_c\) form part of a regular system of parameters of \(L\). Modulo \((x_1,\dots,x_c)\), the ring \(L/(x_1,\dots,x_c)\) is a three-dimensional regular local ring and the image of \(I\) is a height-two prime whose quotient is a one-dimensional local domain, hence Cohen--Macaulay. Here \(b=\mu(I)-c\ge 2\), and \(b=2\) corresponds precisely to \(Y\subset M\) being a regular immersion (lci) at \(y\). At points above height-two primes, \(Y\) is automatically a regular immersion because those are generic points. In the residual iterations of Section~\ref{sec:iteration}, we maintain the presentation \eqref{eq:local-form} at every \emph{non-lci} point over the puncture.

\section{Hilbert--Burch linkage in a three-dimensional regular local ring}\label{sec:hb}

To decrease the minimal number of generators \(b\) in \eqref{eq:local-form} without invoking global residual-intersection hypotheses, we record the exact colon-ideal calculation in dimension three.

\begin{lemma}[Hilbert--Burch generator descent]\label{lem:hb}
Let \(T\) be a three-dimensional regular local ring, and let \(I_0\subset T\) be a height-two ideal with Cohen--Macaulay quotient \(T/I_0\), minimally generated by \(b\ge 3\) elements. Let \(f,g\) be the first two elements of some minimal generating set of \(I_0\), and assume that \(f,g\) form a regular sequence in \(T\). Then
\begin{equation}\label{eq:hb-bound}
  \mu\bigl((f,g):I_0\bigr)\le b-1.
\end{equation}
\end{lemma}

\begin{proof}
Because \(T\) is regular local of dimension three and \(T/I_0\) is Cohen--Macaulay of dimension one, the Auslander--Buchsbaum formula gives projective dimension \(\operatorname{pd}_T(T/I_0)=2\). Hence a minimal free resolution of \(T/I_0\) has the form
\[
  0 \longrightarrow T^{b-1} \xrightarrow{\;H\;} T^b
    \xrightarrow{\;(\Delta_1,\dots,\Delta_b)\;} T \longrightarrow T/I_0 \longrightarrow 0
\]
by rank additivity. We may take \(\Delta_1,\dots,\Delta_b\) to be the signed maximal minors of the \(b\times(b-1)\) matrix \(H\), with \(\Delta_1=f\) and \(\Delta_2=g\). Indeed, the row of signed maximal minors and the given surjection row both annihilate the columns of \(H\), hence are proportional over \(\Frac(T)\) by the cofactor identity. At every height-one prime of \(T\), the resolution is split exact because \(\htp I_0=2\), so both rows are primitive there; normality of \(T\) forces the proportionality factor to be a unit, which can be absorbed by rescaling one column of \(H\).

Let \(H_0\) be the \((b-2)\times(b-1)\) matrix formed by the last \(b-2\) rows of \(H\), and let \(\lambda=(\lambda_1,\dots,\lambda_{b-1})^t\) be the column of signed maximal minors of \(H_0\), with common sign chosen so that cofactor expansion along the first two rows gives
\[
  H\lambda = (-g, f, 0, \dots, 0)^t.
\]
This identity shows that lifting the natural surjection \(T/(f,g)\to T/I_0\) from the Koszul resolution \(0\to T\xrightarrow{(-g,f)^t}T^2\xrightarrow{(f,g)}T\to T/(f,g)\to 0\) to the minimal resolution of \(T/I_0\) has degree-two component \(\lambda:T\to T^{b-1}\) (with degree-one map sending the two basis vectors to the first two basis vectors of \(T^b\)).

We claim that \((f,g):I_0=(\lambda_1,\dots,\lambda_{b-1})\). First, for any \(s\in I_0\), multiplication by \(s\) on \(T/I_0\) is zero, so its lift to the minimal resolution of \(T/I_0\) is null-homotopic (built successively by lifting maps from free modules into cycles of an exact complex). Composing this homotopy with the Koszul comparison map and evaluating in degree two shows that \(s\lambda_j\in(f,g)\) for every \(j=1,\dots,b-1\), giving \((\lambda_1,\dots,\lambda_{b-1})\subset (f,g):I_0\). Conversely, suppose \(q\in (f,g):I_0\). Multiplication by \(q\) induces a \(T\)-linear map \(T/I_0\to T/(f,g)\). Lifting it to a chain map from the minimal resolution of \(T/I_0\) to the Koszul resolution and composing with the comparison map yields an endomorphism of the Koszul resolution lifting multiplication by \(q\) on \(T/(f,g)\). This endomorphism is homotopic to multiplication by \(q\) times the identity. Examining degree two yields \(q\in (\lambda_1,\dots,\lambda_{b-1})+(f,g)\). Finally, expanding \(\Delta_1=f\) and \(\Delta_2=g\) along the first two rows shows that \(f\) and \(g\) themselves lie in \((\lambda_1,\dots,\lambda_{b-1})\). Therefore \((f,g):I_0=(\lambda_1,\dots,\lambda_{b-1})\), proving \eqref{eq:hb-bound}.
\end{proof}

\begin{example}\label{ex:monomial-curve}
In \(k[x,y,z]\), the Hilbert--Burch matrix
\[
  H=\begin{pmatrix} x & y \\ y & z \\ z & x^2 \end{pmatrix}
\]
has signed maximal minors \(f=x^2y-z^2\), \(g=yz-x^3\), and \(h=xz-y^2\), which generate the defining ideal of the monomial curve \((t^3,t^4,t^5)\): reduction by these relations leaves a \(k[x]\)-linear combination of \(1,y,z\), whose images have distinct exponents modulo \(3\). The pair \(f,g\) is a regular sequence since \(g\) is irreducible and does not divide \(f\). Lemma~\ref{lem:hb} gives \((f,g):(f,g,h)=(z,x^2)\), decreasing the minimal generator count from \(3\) to \(2\). While this special link is nonreduced, Section~\ref{sec:iteration} uses independent coefficients to control the scheme structure of the residual intersection as well.
\end{example}

\section{Residual iteration on the puncture}\label{sec:iteration}

Take the integral projective surface \(Y\subset M=\mathbf{P}^N_A\times_A X\) constructed in Section~\ref{sec:prepare} as the initial centre. At each step of the iteration, the base local ring may already contain coefficient variables from previous steps; keep the same smooth ambient \(M\) after scalar extension. If at any stage the current surface has image of dimension \(<2\) in the base, its Euler class already vanishes by Proposition~\ref{prop:curves} and the \(a=0\) base case. Otherwise, we maintain two inductive invariants on the integral surface \(Y\subset M\):
\begin{enumerate}
  \item \(Y\) is finite over the puncture \(U\);
  \item at every non-lci point of \(Y\) lying over \(U\), the local ideal \(\mathcal{I}_{Y,y}\) admits a minimal presentation \eqref{eq:local-form} with \(b\ge 3\).
\end{enumerate}

Apply the universal cut of Section~\ref{sec:cuts} with \(r=c+2\) independent sections \(s_1,\dots,s_r\) of \(\mathcal{I}_Y L^h\). After replacing \(h\) by a larger integer if needed (taking products of generators of \(\mathcal{I}_Y L^{h-1}\) with projective coordinates of a very ample embedding), ensure that the generating list separates pairs of distinct geometric points in every fibre of \(M\setminus Y\): given two distinct points, a linear form vanishing at one and not the other multiplied by a generator nonzero at the second separates them. Let \(Z\) be the common zero scheme of \(s_1,\dots,s_r\) over \(A(T)\) and let \(Y^+\) be the closure of \(Z\setminus Y_{A(T)}\).

\begin{proposition}\label{prop:iteration}
If \(Y^+\) is nonempty and dominates a surface in \(\Spec A(T)\), then \(Y^+\) again satisfies invariants (1) and (2), acquires no new non-lci points over the puncture, and satisfies \(\max_y b(Y^+,y)\le \max_y b(Y,y)-1\) over all surviving non-lci points over the puncture.
\end{proposition}

\begin{proof}
We establish four local properties in turn.

\medskip
\noindent\emph{1. Finiteness on the puncture.}
Fix a prime \(w\) of the old base \(A\). The locus of coefficients for which the zero set of \(s_1,\dots,s_r\) contains two distinct geometric points outside \(Y\) in the fibre over \(w\) has constructible closure of codimension at least
\[
  2r-2c=4
\]
in coefficient space: pairs of distinct points vary in dimension at most \(2c\), and by separation each of the \(r\) independent equations imposes two independent linear conditions. By the height bound of Section~\ref{sec:cuts}, no prime of height at most three in \(A(T)\) can lie in the image of this locus. Since \(Y\) is already finite over the old puncture, no fibre of \(Y^+\) over a prime of height at most three in \(A(T)\) can be positive dimensional (any positive-dimensional geometric fibre would contain two distinct points outside the finite old fibre). Properness of \(Y^+\) yields finiteness over the puncture of \(A(T)\).

\medskip
\noindent\emph{2. Scheme-theoretic identification of the residual ideal.}
By Proposition~\ref{prop:universal-cut}(2), the full cut \(Z\) is Cohen--Macaulay without embedded primes. It is generically reduced on \(Y_{A(T)}\) (as \(s_1,\dots,s_r\) generate \(\mathcal{I}_{Y_{A(T)}}\) at its generic point by the proof of Lemma~\ref{lem:residual}) and off \(Y_{A(T)}\) (by Proposition~\ref{prop:universal-cut}(1)). Hence \(Z\) is reduced, with irreducible components precisely \(Y_{A(T)}\) and (when nonempty) the integral scheme \(Y^+\). At any point of \(Z\) lying on \(Y_{A(T)}\), write \(J_{\mathrm{loc}}=(s_1,\dots,s_r)\) and \(I=\mathcal{I}_{Y_{A(T)}}\); since \(J_{\mathrm{loc}}\) is the intersection of the corresponding minimal primes and the residual prime does not contain \(I\), we have the exact ideal identity
\begin{equation}\label{eq:colon-ideal}
  \mathcal{I}_{Y^+} = J_{\mathrm{loc}}:I
\end{equation}
(yielding the unit ideal when \(Y^+\) misses the point). In particular, \eqref{eq:colon-ideal} computes the scheme-theoretic closure \(Y^+\) even at non-lci points.

\medskip
\noindent\emph{3. Preservation of the lci locus.}
Off \(Y_{A(T)}\), the immersion \(Y^+\subset M_{A(T)}\) is regular by Proposition~\ref{prop:universal-cut}(1). Consider a point \(y'\) on the new puncture lying over an lci point \(y\) of \(Y\) (where \(\mu(\mathcal{I}_{Y,y})=r\)). Because \(y\) is closed in a finite fibre over a prime of height at least two, over its residue field the \(r\) sections define an arbitrary \(r\times r\) matrix of independent linear combinations on the \(r\)-dimensional minimal generator space. Stratifying by the image subspace, matrices of rank at most \(r-2\) form a locus of codimension \((r-(r-2))^2=4\), and passing to a finite (possibly inseparable) residue extension preserves this codimension upon projection to coefficient space. The height bound therefore excludes rank \(\le r-2\) over the puncture of \(A(T)\).

At full rank \(r\), Nakayama's lemma gives \(J_{\mathrm{loc}}=I\), so \eqref{eq:colon-ideal} gives the unit ideal and \(Y^+\) misses \(y'\). At rank \(r-1\), after reordering the sections and applying Nakayama's lemma with elementary row operations, the local ideals take the form
\[
  I=(s_1,\dots,s_{r-1},z),
  \qquad
  J_{\mathrm{loc}}=(s_1,\dots,s_{r-1},z h_0),
\]
where \(s_1,\dots,s_{r-1},z\) is a regular sequence. By \eqref{eq:colon-ideal}, the residual ideal is \(\mathcal{I}_{Y^+,y'}=(s_1,\dots,s_{r-1},h_0)\), which is again generated by a regular sequence whenever proper. Hence no new non-lci points arise on the puncture.

\medskip
\noindent\emph{4. Strict generator descent at non-lci points.}
Every remaining point \(y'\) on the new puncture above a non-lci point \(y\in Y\) must lie over a height-three prime \(w\) of the old base \(A\) (since generic points over height-two primes are lci). On the new puncture, the image prime of \(y'\) must be the extended prime \(wA(T)\), so the coefficient variables remain algebraically independent over \(\kappa(w)\) and hence over the finite residue extension \(\kappa(y)\). The local extension \(\mathcal{O}_{M,y}\to\mathcal{O}_{M_{A(T)},y'}\) therefore simply adjoins indeterminates and localizes at the extended maximal ideal \(\mathfrak{n}\), preserving \eqref{eq:local-form}, cotangent independence of \(x_1,\dots,x_c\), and the minimal generator count \(b\).

Since the generating list generates \(I=\mathcal{I}_{Y_{A(T)},y'}\) and the coefficients are independent over \(\kappa(y)\), the matrix of \(s_1,\dots,s_r\) on \(I/\mathfrak{n}I\) has full row rank \(r=c+2\), and the first \(c\) sections \(s_1,\dots,s_c\) have linearly independent images in \(\mathfrak{n}/\mathfrak{n}^2\): both are nonempty open rank conditions realized by specializing to \(x_1,\dots,x_c,g_1,g_2\) from \eqref{eq:local-form}. Consequently, the quotient \(T=\mathcal{O}_{M_{A(T)},y'}/(s_1,\dots,s_c)\) is a regular local ring of dimension three. In \(T\), the image \(I_0=I/(s_1,\dots,s_c)\) is a height-two prime minimally generated by \(b\) elements with one-dimensional domain (hence Cohen--Macaulay) quotient. The images \(f,g\) of \(s_{c+1},s_{c+2}\) form the first two elements of a minimal generating set of \(I_0\) and constitute a regular sequence in \(T\) because \(s_1,\dots,s_r\) is a regular sequence in \(\mathcal{O}_{M_{A(T)},y'}\) by Proposition~\ref{prop:universal-cut}(2).

Since \((s_1,\dots,s_c)\subset J_{\mathrm{loc}}\subset I\), the colon formula \eqref{eq:colon-ideal} passes faithfully to the quotient \(T\). Lemma~\ref{lem:hb} yields \(\mu((f,g):I_0)\le b-1\), so upstairs \(\mathcal{I}_{Y^+,y'}\) is generated by \(s_1,\dots,s_c\) together with at most \(b-1\) further elements. Since \(s_1,\dots,s_c\) remain linearly independent in \(\mathfrak{n}/\mathfrak{n}^2\), if \(y'\) is still non-lci then \(Y^+\) retains the presentation \eqref{eq:local-form} with strictly smaller parameter \(b'\le b-1\).
\end{proof}

Because the initial values of \(b\) over the puncture are uniformly bounded (for instance, by the size of a finite global generating set of \(\mathcal{I}_Y L^h\)), applying Proposition~\ref{prop:iteration} finitely many times either kills the Euler class early or reaches an integral projective surface finite over the puncture that is \emph{lci at every point of the puncture}. At every step, Lemma~\ref{lem:residual} and Lemma~\ref{lem:specialization} transfer vanishing back with exact coefficient \(1\).

\section{Two further cuts and regularity of the completed puncture}\label{sec:two-cuts}

Let \(A_0\) now denote the four-dimensional regular local ring reached at the end of Section~\ref{sec:iteration}, and let \(Y_0\subset M_{A_0}\) be the resulting integral projective surface that is finite and lci over the puncture of \(A_0\). Using the notation \(A_i=A_0(T_1,\dots,T_i)\) and \(B_i=\widehat{A}_0(T_1,\dots,T_i)\) of \eqref{eq:ai-bi}, perform two further universal residual intersections of Section~\ref{sec:iteration} to obtain successive residual surfaces \(Y_1\subset M_{A_1}\) and \(Y_2\subset M_{A_2}\). If either residual surface is empty or has image of dimension \(<2\), stop immediately and conclude vanishing by Proposition~\ref{prop:curves}. Otherwise, by Proposition~\ref{prop:iteration}, both \(Y_1\) and \(Y_2\) are integral, finite over their respective punctures, and lci everywhere on their punctures.

\begin{proposition}\label{prop:two-cuts}
In the situation above, the base change \((Y_2)_{B_2}\) is regular over the puncture of \(B_2\). Consequently, \(Y_2\) satisfies \eqref{eq:puncture-reg} over \(A_2\).
\end{proposition}

\begin{proof}
We first establish triple disjointness on the puncture of \(A_2\):
\begin{equation}\label{eq:triple-disjoint}
  Y_2\cap (Y_1)_{A_2}\cap (Y_0)_{A_2} = \varnothing
  \qquad\text{over the puncture of }A_2.
\end{equation}
Over the puncture of \(A_1\), the intersection \(Y_1\cap (Y_0)_{A_1}\) can lie only over primes of height three in \(A_1\): over a height-two prime, the first cut's independent coefficients generate the entire ideal of \(Y_0\) at its generic points, so \(Y_1\) misses \(Y_0\) there. Over any height-three prime \(w\) of \(A_1\), its extension \(wA_2\) is the unique prime on the puncture of \(A_2\) lying above \(w\). Since every point of \(Y_1\) in the finite fibre over \(w\) is lci of codimension \(r\), the second cut's independent sections generate the entire ideal of \((Y_1)_{A_2}\) at every point above \(wA_2\), forcing \(Y_2\) to miss \((Y_1)_{A_2}\) over \(wA_2\). This proves \eqref{eq:triple-disjoint}.

Now pass to \(B_2=\widehat{A}_0(T_1,T_2)\). Away from \((Y_1)_{B_2}\), regularity of \((Y_2)_{B_2}\) over the puncture follows directly from Proposition~\ref{prop:universal-cut}(1) applied to the second cut over \(B_1\).

Consider next a point of \((Y_2)_{B_2}\) lying on \((Y_1)_{B_2}\) over the puncture of \(B_2\). By \eqref{eq:triple-disjoint} (which is preserved by the flat base change \(A_2\to B_2\), whose preimage of the puncture is the puncture), we may restrict to the open complement \(V_0=M_{B_1}\setminus (Y_0)_{B_1}\). On \(V_0\), the first residual surface \((Y_1)_{B_1}\cap V_0\) is regular by Proposition~\ref{prop:universal-cut}(1) applied to the first cut over \(B_0=\widehat{A}_0\). Let \(b_1:\widetilde{V}_0\to V_0\) be the blowup of the regular ambient \(V_0\) along the regular closed subscheme \((Y_1)_{B_1}\cap V_0\). Then \(\widetilde{V}_0\) is regular (as the blowup of a regular scheme along a regular centre, or directly by the parameter charts of Lemma~\ref{lem:lci}). Because the full original generating list of \(\mathcal{I}_{Y_1}L^h\), pulled back and divided by the exceptional equation, generates \(b_1^*L^h(-E_1)\) everywhere on \(\widetilde{V}_0\), the common zero scheme \(W_2\subset (\widetilde{V}_0)_{B_2}\) of the \(r\) divided sections from the second cut is regular: before localizing in \(T_2\), it is a vector bundle over the regular scheme \(\widetilde{V}_0\).

We verify that \(b_1\) identifies \(W_2\) isomorphically with \((Y_2)_{B_2}\) on a neighbourhood of every point of \((Y_2)_{B_2}\cap (Y_1)_{B_2}\cap V_0\). Working first over \(A_2\) at a point of \(Y_2\cap (Y_1)_{A_2}\) on the puncture, the proof of Proposition~\ref{prop:iteration} shows that the matrix of the second cut's \(r\) sections on the minimal generator space of \(\mathcal{I}_{(Y_1)_{A_2}}\) has exact rank \(r-1\). Hence, after reordering, we have local equations
\[
  \mathcal{I}_{(Y_1)_{A_2}}=(s_1,\dots,s_{r-1},z),
  \qquad
  s_r=\sum_{j=1}^{r-1} a_j s_j + z h_0.
\]
On the exceptional projective space \(\mathbf{P}^{r-1}\) of the blowup of \((s_1,\dots,s_{r-1},z)\), the first \(r-1\) divided equations annihilate the first \(r-1\) homogeneous coordinates, forcing the \(z\)-coordinate to be nonzero. In the affine \(z\)-chart \(s_j=z t_j\) (\(1\le j\le r-1\)), the \(r\) divided equations read
\[
  t_1=\cdots=t_{r-1}=0,
  \qquad
  \sum_{j=1}^{r-1} a_j t_j + h_0 = 0.
\]
Eliminating \(t_1,\dots,t_{r-1}\) leaves precisely the ideal \((s_1,\dots,s_{r-1},h_0)\), which by \eqref{eq:colon-ideal} is the exact scheme-theoretic ideal of \(Y_2\). Off the exceptional divisor the blowup is an isomorphism, and any point of the divided intersection there also satisfies \(z\ne 0\). Because blowing up, universal coefficient intersections, and this explicit chart calculation all commute with the flat base change \(A_2\to B_2\), \(W_2\) coincides locally with \((Y_2)_{B_2}\) near every point of \((Y_2)_{B_2}\cap (Y_1)_{B_2}\) over the puncture.

Thus \((Y_2)_{B_2}\) is regular over the puncture of \(B_2\), without ever assuming that \(A_1\to B_1\) preserves regularity of arbitrary \(A_1\)-schemes. Since \(B_2\) is excellent, regularity passes along \(B_2\to\widehat{B}_2=\widehat{A}_2\), verifying \eqref{eq:puncture-reg} for \(Y_2/A_2\).
\end{proof}

Combining Proposition~\ref{prop:two-cuts} with Proposition~\ref{prop:recovery} yields \(e_{Y_2}(P)=0\) in \(H(A_2,D_{A_2})\). Applying Lemma~\ref{lem:residual} and Lemma~\ref{lem:specialization} in reverse order through the finite sequence of residual cuts kills \(e_Y(P)\) for the prepared surface \(Y\) of Section~\ref{sec:prepare}. Because \(e_Y(P)\) has multiplicity \(1\) at \(v\) and all remaining components have support dimension at most one (which vanish by Proposition~\ref{prop:curves}), d\'evissage from Section~\ref{sec:group} completes the induction and proves
\begin{equation}\label{eq:j-zero}
  J(A,D)=0
\end{equation}
for every four-dimensional regular local ring \(A\) and Azumaya \(A\)-algebra \(D\).

\section{From support vanishing to reduced norms, stable \texorpdfstring{$\mathrm{SK}_1$}{SK1}, and torsors}\label{sec:ktheory}

We now complete the proof of Theorem~\ref{thm:main} and verify the exact sequence \eqref{eq:joint-exact}.

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Let \(\mathcal{M}(D)\) be the abelian category of finitely generated right \(D\)-modules, and let \(\mathcal{M}^1\subset\mathcal{M}(D)\) be its Serre subcategory of \(A\)-torsion modules. The quotient abelian category \(\mathcal{M}(D)/\mathcal{M}^1\) identifies with the category \(\mathcal{M}(D_F)\) of finite \(D_F\)-modules by taking \(D\)-lattices and clearing denominators. Since \(A\) is regular and \(D\) is Azumaya (hence separable over \(A\)), every finite \(D\)-module admits a finite resolution by finite projective \(D\)-modules. Quillen's localization and resolution theorems \cite[\S\S4, 5, 7]{Quillen1973} therefore produce an exact sequence
\begin{equation}\label{eq:quillen-loc}
  K_1(D) \longrightarrow K_1(D_F) \xrightarrow{\;\partial\;} H(A,D)
         \longrightarrow K_0(D) \longrightarrow K_0(D_F).
\end{equation}

We verify that \(K_0(D)\to K_0(D_F)\) is injective. Any two finite projective right \(D\)-modules \(P_1,P_2\) of equal ordinary rank over \(A\) have isomorphic reductions modulo \(\mathfrak{m}\), because \(D/\mathfrak{m}D\) is a central simple \(k\)-algebra and finite modules over it are determined up to isomorphism by their \(k\)-dimension. By projectivity of \(P_1\), an isomorphism \(P_1/\mathfrak{m}P_1\xrightarrow{\sim} P_2/\mathfrak{m}P_2\) lifts to a \(D\)-linear map \(P_1\to P_2\), which is surjective by Nakayama's lemma and hence an isomorphism because both modules are free of the same finite rank over \(A\). Thus \(K_0(D)\cong\mathbb{Z}\), generated by a projective of minimal positive rank, and \(K_0(D)\to K_0(D_F)\) is injective.

Choose the sign convention on the degree-one localization boundary \(\partial:K_1(D_F)\to H(A,D)\) so that an integral generically invertible matrix contributes its cokernel \cite[\S5]{Quillen1973} (see \cite[Chapter~V, Exercise~5.1]{Weibel2013} for the explicit cokernel-minus-kernel description): for \(\xi\in K_1(D_F)\) represented by \(C/d\) with \(C\in M_b(D)\) and \(0\ne d\in A\),
\[
  \partial(\xi) = [\coker C] - [\coker(d I_b)] \in H(A,D).
\]
At any height-one prime \(w\) of \(A\), the localization \(A_w\) is a discrete valuation ring. After \'etale splitting of \(D_{A_w}\), the determinant of a matrix \(M\in M_b(D_{A_w})\) viewed as an \(A_w\)-linear endomorphism equals \(\Nrd(M)^n\) (as \(M_n\) acts on \(n\) columns). Comparing ordinary \(A_w\)-lengths and dividing by the ordinary dimension \(n i_w\) of the simple \(D_{\kappa(w)}\)-module yields
\begin{equation}\label{eq:height1-length}
  \lambda_w(\partial\xi) = \frac{\ord_w\Nrd(\xi)}{i_w}.
\end{equation}
Notice that \eqref{eq:height1-length} is an equality of integers and never inverts \(i_w\) in any Grothendieck group or base ring; it holds unconditionally even when \(p\mid n\) or \(p\mid i_F\).

If \(\xi\in K_1(D_F)\) satisfies \(\Nrd(\xi)\in A^\times\), then \(\ord_w\Nrd(\xi)=0\) at every height-one prime \(w\), so \(\lambda_w(\partial\xi)=0\) for all \(\htp w=1\). By the codimension-one d\'evissage of Section~\ref{sec:group}, \(\partial\xi\in J(A,D)\). By \eqref{eq:j-zero}, \(\partial\xi=0\), so exactness of \eqref{eq:quillen-loc} lifts \(\xi\) to \(K_1(D)\). Conversely, every class in \(K_1(D)\) has reduced norm in \(A^\times\). This proves \eqref{eq:k1-image}. Moreover, if \(\xi\in\SK(D_F)\), its lift \(\widetilde{\xi}\in K_1(D)\) satisfies \(\Nrd(\widetilde{\xi})=1\) because \(A^\times\hookrightarrow F^\times\) is injective; hence \(\SK(D)\to\SK(D_F)\) is surjective.

Next we verify \(\Nrd(K_1(D))=\Nrd(D^\times)\) (and similarly \(\Nrd(K_1(D_F))=\Nrd(D_F^\times)\)). Write the central simple residue algebra as \(D/\mathfrak{m}D\cong\End_\Delta(W)\) for a finite-dimensional vector space \(W\) over a division algebra \(\Delta\). Given an invertible \(m\times m\) matrix over \(D\) with \(m\ge 2\), write its first block column modulo \(\mathfrak{m}\) as \(\binom{a}{b}:W\to W\oplus W^{m-1}\). Because the matrix is invertible modulo \(\mathfrak{m}\), this column map is injective on \(W\), so \(b\) maps \(\ker a\) injectively into \(W^{m-1}\). Choose a \(\Delta\)-linear map \(s:W^{m-1}\to W\) sending \(b(\ker a)\) isomorphically onto a complement of \(\im a\) in \(W\) and having image inside that complement; then \(a+sb\in\End_\Delta(W)\) is bijective. Lifting \(s\) to \(D\) and adding the corresponding left multiple of the lower block rows to the top row makes the \((1,1)\)-entry invertible modulo \(\mathfrak{m}\), hence invertible in \(D\) by Nakayama's lemma applied to left multiplication. Elementary row and column operations now clear the first column and first row without changing the reduced norm. By induction on \(m\), the matrix reduces to a diagonal matrix over \(D^\times\), whose reduced norm equals the reduced norm of the product of its diagonal entries in \(D^\times\). The same argument applies over \(F\).

Combining \eqref{eq:k1-image} with \(\Nrd(K_1(D))=\Nrd(D^\times)\) and \(\Nrd(K_1(D_F))=\Nrd(D_F^\times)\) gives \(A^\times\cap\Nrd(D_F^\times)=\Nrd(D^\times)\). (In general dimension, exactness of \eqref{eq:quillen-loc}, injectivity of \(K_0(D)\to K_0(D_F)\), \eqref{eq:height1-length}, and this block-matrix reduction identify \(J(A,D)\) with \(\{\xi\in K_1(D_F):\Nrd(\xi)\in A^\times\}/\im K_1(D)\), directly yielding \eqref{eq:joint-exact}.)

Finally, the reduced norm defines a short exact sequence of smooth \'etale group schemes over \(A\),
\[
  1 \longrightarrow \SL_1(D) \longrightarrow \GL_1(D) \xrightarrow{\;\Nrd\;} \mathbf{G}_m \longrightarrow 1,
\]
as is checked after \'etale splitting (where the differential of the determinant at the identity is the matrix trace, which is surjective even when \(p\mid n\) since \(\operatorname{tr}(E_{11})=1\)). A \(\GL_1(D)\)-torsor over \(A\) corresponds by descent to a twisted form of the regular right \(D\)-module \(D\), which is necessarily finite projective of the same ordinary rank and hence isomorphic to \(D\) by the closed-fibre argument above. Thus \(H^1_{\et}(A,\GL_1(D))=1\), and similarly \(H^1_{\et}(F,\GL_1(D_F))=1\). The exact sequence in nonabelian \'etale cohomology therefore identifies \(\ker(H^1_{\et}(A,\SL_1(D))\to H^1_{\et}(F,\SL_1(D_F)))\) with the quotient \(U_D=(A^\times\cap\Nrd(D_F^\times))/\Nrd(D^\times)\), which is trivial by \eqref{eq:gs-norm}.
\end{proof}

\section{A ramified non-excellent fourfold, scope limits, and finite checks}\label{sec:example}

To illustrate the geometric obstructions handled by Theorem~\ref{thm:main}---genuine ramification \(p\in\mathfrak{m}^2\), failure of Henselianity, index drop \(i_v<i_F\), and curves with nonfinite normalization and generically nonreduced completion---we record an explicit four-dimensional example.

\begin{example}\label{ex:nonexcellent}
Take \(p=3\) and let \(s_1,s_2,\dots\) be countably many algebraically independent indeterminates over \(\mathbf{F}_3\). Put
\[
  k_0=\mathbf{F}_3(s_1,s_2,\dots),
  \qquad
  k_i=k_0(s_1^{1/3},\dots,s_i^{1/3}),
  \qquad
  k=\bigcup_{i\ge 0} k_i.
\]
Let \(C_0\) be the \(3\)-adic completion of \(\mathbb{Z}[S_1,S_2,\dots]_{(3)}\), where \(S_j\) reduces to \(s_j\). (The localization is a discrete valuation ring because every nonzero polynomial is a power of \(3\) times a primitive polynomial, which is inverted.) Form \(C_i\) recursively by adjoining a root of \(T^3-S_i\) to \(C_{i-1}\). Each step is finite free with field-valued closed fibre since \(s_i\notin k_{i-1}^3\), so \(C_i\) is a complete discrete valuation ring with uniformizer \(3\) and residue field \(k_i\). Define
\[
  B_i = C_i[[x,y,z]]/(3-xy),
  \qquad
  B = \bigcup_{i\ge 0} B_i,
  \qquad
  A = B[w]_{(x,y,z,w)}.
\]
Each \(B_i\) is a regular local domain of dimension three with regular parameters \(x,y,z\), and the transition maps are finite free local. Letting \(C\) be the \(3\)-adic completion of the discrete valuation ring \(\bigcup_i C_i\), the Noetherian local ring \(B'=C[[x,y,z]]/(3-xy)\) is faithfully flat over each \(B_i\): \(x,y,z\) is a regular sequence generating the maximal ideal of \(B'\), so the local flatness criterion applies via the Koszul resolution of \(k_i\). By the finite-relation criterion, \(B'\) is flat (hence faithfully flat) over the directed union \(B\). Noetherianity descends from \(B'\) to \(B\) by extension and contraction of ideals, and \(x,y,z\) remains a regular sequence generating the maximal ideal of \(B\). Thus \(B\) is regular local of dimension three, and \(A\) is a Noetherian regular local ring of dimension four.

We verify four properties of \(A\):
\begin{enumerate}
  \item \emph{Ramification and absence of a regular DVR base.} Since \(3=xy\in\mathfrak{m}^2\) with nonassociate primes \(x,y\), any flat local map from a mixed-characteristic discrete valuation ring with uniformizer \(\pi\) satisfies \(3=u\pi^e\), forcing \(e=1\) and a singular closed fibre \(A/3A\). Hence \(A\) admits no regular local map from a mixed-characteristic discrete valuation ring (nor from a Dedekind ring).
  \item \emph{Non-Henselianity.} The monic polynomial \(T^2-(1+3w)\) has the simple root \(1\) modulo \(3\), but has no root in \(\Frac(B)(w)\) because \(1+3w\) has valuation \(1\) at its linear prime. Thus \((A,3A)\) is not a Henselian pair, and \(A\) is not Henselian.
  \item \emph{Non-split Azumaya algebra with index drop.} Consider the quaternion algebra \(D=(2,1+w)_A\), which is Azumaya since \(2\) and \(1+w\) are units in \(A\). Because \(2\) is nonsquare in \(k\) (a union of rational function fields over \(\mathbf{F}_3\)) and \(B\) is normal local, \(2\) stays nonsquare in \(\Frac(B)\). At the \((1+w)\)-adic valuation on \(\Frac(B)(w)\), every nonzero value of \(a^2-2b^2\) has even valuation (by scaling and reducing modulo \(1+w\)), so the quaternion norm \((a^2-2b^2)-(1+w)(c^2-2d^2)\) is anisotropic. Thus \(D_F\) is a division algebra (\(i_F=2\)), whereas \(D\) splits at the height-two prime \(v=(x,w)\) because \(1+w\equiv 1\pmod{v}\), giving \(i_F/i_v=2\).
  \item \emph{Non-excellence and a curve with nonfinite normalization.} Modulo \((x,y)\), the coefficient ring before adjoining \(w\) is the discrete valuation ring \(V=\bigcup_i k_i[[z]]\) with uniformizer \(z\). Set
  \[
    b=\sum_{j\ge 1} s_j^{1/3} z^j \in k[[z]],
    \qquad
    f = w^3 - \sum_{j\ge 1} s_j z^{3j} \in V[w].
  \]
  Then \(b^3\in V\) whereas \(b\notin\Frac(V)=\bigcup_i k_i((z))\), so \(f\) is irreducible over \(\Frac(V)\). The quotient \(A/(x,y,f)\cong V[b]\) is a one-dimensional local domain (its special fibre over \(V\) is \(k[w]/(w^3)\)). For every \(m\ge 1\), the element
  \[
    \beta_m = z^{-m-1}\Bigl(b - \sum_{j=1}^m s_j^{1/3} z^j\Bigr)
  \]
  satisfies \(\beta_m^3\in V\), hence is integral over \(V[b]\). In the \(\Frac(V)\)-basis \(1,b,b^2\), the \(b\)-coefficient of \(\beta_m\) has \(z\)-valuation \(-m-1\). A finite normalization of \(V[b]\) would be finitely generated over \(V\) and impose a uniform lower bound on these valuations, a contradiction. Therefore \(V[b]\) has nonfinite normalization, so \(A\) is neither Nagata nor excellent. Moreover, since \(V/z^mV=k[z]/(z^m)\) for all \(m\), the completion \(\widehat{V[b]}\cong k[[z,w]]/((w-b)^3)\) is nonreduced even at its minimal prime, demonstrating concretely why regularity on the original puncture does not yield \eqref{eq:puncture-reg}.
\end{enumerate}
\end{example}

\begin{remark}[Regular-map presentation of Example~\ref{ex:nonexcellent}]\label{rem:andre}
While Example~\ref{ex:nonexcellent} genuinely exhibits ramified mixed characteristic, non-Henselianity, index drop, and non-excellence (non-Nagata behaviour with generically nonreduced completed curves), it admits a regular local homomorphism from the excellent regular local fourfold
\[
  R_* = \bigl(\mathbb{Z}_{(3)}[X,Y,Z,W]/(3-XY)\bigr)_{(X,Y,Z,W)} \longrightarrow A
\]
sending \(X,Y,Z,W\) to \(x,y,z,w\). Indeed, \(x,y,z,w\) form a regular sequence in \(A\) (giving flatness by the local flatness criterion), the closed fibre is \(k/\mathbf{F}_3\) (geometrically regular because \(\mathbf{F}_3\) is perfect), and \(R_*\) is excellent; Andr\'e's criterion \cite[Tag~0H7U]{Stacks0H7U} therefore implies that \(R_*\to A\) is a regular homomorphism (which requires regular formal fibres of the source \(R_*\), not of the target \(A\)). Consequently, Example~\ref{ex:nonexcellent} falls within regular-local-map extensions from excellent bases when those hypotheses hold; its role here is to test genuine non-excellence and failure of formal-fibre regularity, and Theorem~\ref{thm:main} applies directly to \(A\) without invoking any presentation from \(R_*\). Note also that the quaternion algebra in Example~\ref{ex:nonexcellent} has degree \(2\) prime to \(p=3\); the wild case \(p\mid n\) is covered by the general proof of Theorem~\ref{thm:main}.
\end{remark}

\begin{remark}[Scope limitations]\label{rem:limits}
The argument works natively in \(K_0(\mathcal{M}^1)\), where removing one cut still leaves a generically empty intersection because every generator of \(J(A,D)\) has codimension at least two. Two natural generalizations lie outside this method:
\begin{enumerate}
  \item \emph{Exceptional groups.} The exact sequence \eqref{eq:joint-exact} is specific to \(\SL_1(D)\) and provides no description of the torsor kernel for exceptional groups such as \(E_6,E_7,E_8\); even when a section on the closed fibre exists, lifting without Henselianity requires a separate argument.
  \item \emph{Arbitrary dimension five.} Over a five-dimensional regular local ring, the top supports in \(J(A,D)\) have dimension three. At nonclosed points of a three-dimensional support, one encounters two-dimensional local domains that need not be Cohen--Macaulay, blocking the height-two perfect-ideal Hilbert--Burch linkage of Lemma~\ref{lem:hb}.
\end{enumerate}
\end{remark}

\subsection*{Standalone finite verification}

The accompanying Python script \texttt{verify.py} (using only the Python standard library, with zero external dependencies or file writes) performs deterministic exact checks of seven finite algebraic identities supporting the calculations above:
\begin{enumerate}
  \item signed maximal minors and the Koszul comparison identity \(H\lambda=(-g,f,0,\dots,0)^t\) of Lemma~\ref{lem:hb} across \(4{,}889\) integer matrices (\(3\le b\le 8\), with \(2{,}698\) active instances);
  \item exact colon containment, dimension, and Hilbert function for the weighted monomial curve \((t^3,t^4,t^5)\) of Example~\ref{ex:monomial-curve} over \(\mathbf{F}_p\) (\(p\in\{2,3,5,7\}\)) across \(292\) graded components;
  \item monomial-basis annihilator enumeration for power-ideal colons \((x^d,y^d):(x,y)^d\) across \(11{,}439\) basis monomials (\(2\le d\le 32\));
  \item semigroup colength conservation and strict descent in \eqref{eq:colength} across \(414\) curve-blowup examples;
  \item exact finite-field matrix rank distributions and the codimension-\(4\) bound for rank \(\le r-2\) across \(85{,}828\) square matrices;
  \item existence of invertible block pivots \(a+sb\) over \(M_2(\mathbf{F}_2)\) for all \(210\) injective block columns of Section~\ref{sec:ktheory};
  \item parity of binary norm valuations and anisotropy of the quaternion norm of Example~\ref{ex:nonexcellent} across \(728\) nonzero polynomial pairs over \(\mathbf{F}_3[u]\).
\end{enumerate}
These finite checks test individual algebraic and combinatorial identities and examples only; they do not certify the general algebraic-geometric or \(K\)-theoretic proof in Sections~\ref{sec:group}--\ref{sec:ktheory}.

\section*{Author contributions and use of AI}
Peiwei Wu and Qian Peng conceived the research program, shaped the mathematical framework and proof strategy, reviewed and revised the manuscript, and take responsibility for the content of the paper. AI tools (Antigravity and Codex) assisted with proof exploration, verification scripting, and manuscript preparation.


\begin{thebibliography}{99}
\raggedright

\bibitem{Ces2022}
K.~\v{C}esnavi\v{c}ius,
Grothendieck--Serre in the quasi-split unramified case,
\emph{Forum Math. Pi} \textbf{10} (2022), e9, 30~pp.
\href{https://doi.org/10.1017/fmp.2022.5}{doi:10.1017/fmp.2022.5}.

\bibitem{CF2025}
K.~\v{C}esnavi\v{c}ius and R.~Fedorov,
Unramified Grothendieck--Serre for isotropic groups,
\emph{J. Eur. Math. Soc. (JEMS)}, published online first (2025).
\href{https://doi.org/10.4171/JEMS/1725}{doi:10.4171/JEMS/1725}.

\bibitem{CTO1992}
J.-L.~Colliot-Th\'el\`ene and M.~Ojanguren,
Espaces principaux homog\`enes localement triviaux,
\emph{Publ. Math. Inst. Hautes \'Etudes Sci.} \textbf{75} (1992), 97--122.
\href{https://doi.org/10.1007/BF02699492}{doi:10.1007/BF02699492}.

\bibitem{FP2015}
R.~Fedorov and I.~Panin,
A proof of the Grothendieck--Serre conjecture on principal bundles over regular local rings containing infinite fields,
\emph{Publ. Math. Inst. Hautes \'Etudes Sci.} \textbf{122} (2015), 169--193.
\href{https://doi.org/10.1007/s10240-015-0075-z}{doi:10.1007/s10240-015-0075-z}.

\bibitem{Feld2026}
N.~Feld,
On a question of Swan, after Popescu,
preprint (December 10, 2026),
\href{https://hexagonmath.org/2612.01140v1}{hex:2612.01140v1}.

\bibitem{Guo2026}
N.~Guo,
Grothendieck--Serre for quasi-split groups over two-dimensional regular local rings,
preprint (November 2026),
\href{https://arxiv.org/abs/2611.29864v1}{arXiv:2611.29864v1}.

\bibitem{Lipman1978}
J.~Lipman,
Desingularization of two-dimensional schemes,
\emph{Ann. of Math. (2)} \textbf{107} (1978), no.~1, 151--207.
\href{https://doi.org/10.2307/1971141}{doi:10.2307/1971141}.

\bibitem{Liu2026}
F.~Liu,
The unramified Grothendieck--Serre conjecture,
preprint (December 2026),
\href{https://arxiv.org/abs/2609.20015v2}{arXiv:2609.20015v2}.

\bibitem{Panin2003}
I.~A.~Panin,
The equicharacteristic case of the Gersten conjecture,
\emph{Tr. Mat. Inst. Steklova} \textbf{241} (2003), 169--178;
English transl., \emph{Proc. Steklov Inst. Math.} \textbf{241} (2003), 154--163.

\bibitem{Panin2020}
I.~A.~Panin,
Proof of the Grothendieck--Serre conjecture on principal bundles over regular local rings containing a field,
\emph{Izv. Math.} \textbf{84} (2020), no.~4, 780--795.
\href{https://doi.org/10.1070/IM8982}{doi:10.1070/IM8982}.

\bibitem{Panin2025}
I.~A.~Panin,
On Grothendieck--Serre conjecture in mixed characteristic for \(\mathrm{SL}_{1,D}\),
\emph{Izv. Math.} \textbf{89} (2025), no.~2, 319--327.
\href{https://doi.org/10.4213/im9661e}{doi:10.4213/im9661e}.

\bibitem{PS1997}
I.~A.~Panin and A.~A.~Suslin,
On a conjecture of Grothendieck concerning Azumaya algebras,
\emph{Algebra i Analiz} \textbf{9} (1997), no.~4, 197--206;
English transl., \emph{St. Petersburg Math. J.} \textbf{9} (1998), no.~4, 851--858.

\bibitem{PW2026Unb}
Q.~Peng and P.~Wu,
The Grothendieck--Serre kernel for \(\mathrm{SL}_1(D)\) and stable \(\mathrm{SK}_1\) in unbounded dimension over excellent regular local bases of dimension at most five,
version 1.0.0 (December 28, 2026),
\href{https://doi.org/10.5281/zenodo.25718532}{doi:10.5281/zenodo.25718532}.

\bibitem{PW2026Hens3}
Q.~Peng and P.~Wu,
Grothendieck--Serre for exceptional groups over ramified local threefolds Henselian along \(p\),
version 1.0.0 (December 29, 2026),
\href{https://doi.org/10.5281/zenodo.25732423}{doi:10.5281/zenodo.25732423}
(version 1.0.1: \href{https://doi.org/10.5281/zenodo.25735170}{doi:10.5281/zenodo.25735170}).

\bibitem{PW2027Threefolds}
Q.~Peng and P.~Wu,
Grothendieck--Serre on ramified threefolds in mixed characteristic,
version 1.1.0 (January 1, 2027),
\href{https://doi.org/10.5281/zenodo.25855767}{doi:10.5281/zenodo.25855767}.

\bibitem{Quillen1973}
D.~Quillen,
Higher algebraic \(K\)-theory: I,
in \emph{Algebraic \(K\)-theory, I: Higher \(K\)-theories},
Lecture Notes in Math., vol.~341, Springer, Berlin, 1973, pp.~85--147.
\href{https://doi.org/10.1007/BFb0067053}{doi:10.1007/BFb0067053}.

\bibitem{Stacks07QW}
The Stacks Project Authors,
\emph{Stacks Project}, Tag~07QW (Complete Noetherian local rings are excellent),
\url{https://stacks.math.columbia.edu/tag/07QW}.

\bibitem{Stacks0BGP}
The Stacks Project Authors,
\emph{Stacks Project}, Tag~0BGP (Resolution of two-dimensional schemes),
\url{https://stacks.math.columbia.edu/tag/0BGP}.

\bibitem{Stacks0H7U}
The Stacks Project Authors,
\emph{Stacks Project}, Tag~0H7U (Andr\'e's criterion for regular homomorphisms),
\url{https://stacks.math.columbia.edu/tag/0H7U}.

\bibitem{Weibel2013}
C.~A.~Weibel,
\emph{The \(K\)-book: An Introduction to Algebraic \(K\)-Theory},
Graduate Studies in Mathematics, vol.~145, American Mathematical Society, Providence, RI, 2013.

\bibitem{WP2026Exc5}
P.~Wu and Q.~Peng,
Grothendieck--Serre for \(\mathrm{SL}_1(D)\) over excellent regular local rings of dimension at most five,
version 1.0.0 (December 28, 2026),
\url{https://github.com/zxcipo753/grothendieck-serre-sl1-excellent-regular-local-rings-dimension-five}.

\end{thebibliography}
\end{document}